\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=25mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{microtype,array,needspace}
\usepackage{indentfirst}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{inputthm}[theorem]{Theorem}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\eps}{\varepsilon}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\N}{\mathrm N}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\GR}{\Gamma_{\R}}
\newcommand{\HH}{\mathcal H}
\newcommand{\HD}{\mathcal H^{+}}
\newcommand{\ff}{\mathfrak f}
\newcommand{\pp}{\mathfrak p}

\newcommand{\BK}{\mathcal B_K}

\hypersetup{pdfauthor={Baiying Liu},pdftitle={Landau--Siegel zeros over varying number fields}}
\title{Landau--Siegel zeros over varying number fields}
\makeatletter
\newcommand{\address}[1]{\gdef\@address{#1}}
\newcommand{\email}[1]{\gdef\@email{#1}}
\let\paper@author\author
\renewcommand{\author}[2][]{\paper@author{#2}}
\newcommand{\printauthorcontact}{\par\bigskip
  \begin{flushleft}\small
  \@address\\
  \href{mailto:\@email}{\texttt{\@email}}
  \end{flushleft}}
\makeatother
\author[Baiying Liu]{Baiying Liu}
\address{Department of Mathematics,
Purdue University,
West Lafayette, IN 47907, USA}
\email{liu2053@purdue.edu}
\date{}
\begin{document}
\maketitle
\begingroup
\makeatletter
\def\Hy@footnote@currentHref{date.note}
\makeatother
\renewcommand{\thefootnote}{}
\footnotetext{
\par\smallskip
\noindent The research of the author is partially supported by the Simons Foundation Grant MPS-TSM-00006679.}
\endgroup
\begin{abstract}
Let $K$ be a number field of degree $n$ and absolute discriminant $D_K$.
We give a direct arithmetic proof that every real zero
$\beta\in(0,1)$ of $\zeta_K$ satisfies
\[
 (1-\beta)\{\log D_K+n\log(2n)+6n+1\}\geq\frac1{1370}.
\]
The bound is explicit for arbitrary varying fields, including nonnormal
fields, and gives $(1-\beta)\log D_K\gg1/\log(2n)$ for $K\ne\Q$.
Exceptional-zero exclusion over each fixed base field was obtained by
Banks and, independently, Frei--Kai. The proof here combines OpenAI's
determinant method, Masser's zero estimate as used by Kerr, and Banks'
selected-embedding calculation. The resulting
bound is expressed directly in the degree and discriminant of $K$, without
introducing those of its normal closure.

Stronger nonvanishing conclusions follow from recent half-plane results
and positivity. The contribution here is an arithmetic proof with fully displayed
dependence on the varying field, using neither those half-plane results nor earlier zero-exclusion results for real Dirichlet $L$-functions or Hecke characters.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:introduction}
In this paper, we reconsider the Landau--Siegel zeros problem over
arbitrary number fields. Banks~\cite{BanksBase} and, independently,
Frei--Kai~\cite{FreiKai} already exclude exceptional zeros over each fixed
base field, with constants depending on that field. Our purpose is to
give an arithmetic proof with absolute numerical constants and explicit
degree, discriminant, conductor and archimedean dependence as the field
varies. The fixed-field comparison is given in
Section~\ref{subsec:fixed-field-comparison}.

\subsection{The real-zero estimate}\label{subsec:main-real}
First, we state the real-zero estimate for arbitrary number
fields and its quadratic-extension consequence. The determinant estimate
of Section~\ref{sec:direct} and the prime-sum comparison of
Section~\ref{sec:real-zeros} supply the proof.

Let $n=[K:\Q]$, let $D_K$ be the absolute discriminant of $K$, and put
\[
 \BK=\log D_K+n\log(2n)+6n+1.
\]
All logarithms are natural.

\begin{theorem}\label{thm:zeta-main}
For every number field $K$ and every real zero $\beta\in(0,1)$ of
$\zeta_K(s)$,
\begin{equation}\label{eq:zeta-main}
 1-\beta\geq\frac1{1370\,\BK}.
\end{equation}
\end{theorem}

The field $K$ may be nonnormal, with unrestricted degree. Retaining
the exact real-zero resolvent and choosing the logarithmic-derivative
parameter separately from the prime cutoff gives $1370$
(Section~\ref{subsec:cutoff-optimization}). The $n\log n$ term remains.

The consequence $n\leq2\log D_K$ of Minkowski's bound
(Appendix~\ref{app:constant-audit}) gives, for $K\ne\Q$,
\begin{equation}\label{eq:degree-shape}
 (1-\beta)\log D_K\geq
 \frac1{1370\{14+2\log(2n)\}}
 \geq\frac1{21920\log(2n)}.
\end{equation}
The assertion for $K=\Q$
is vacuous, since $\zeta_\Q$ has no real zero in $(0,1)$.

\begin{corollary}\label{cor:quadratic-main}
Let $F/K$ be quadratic, $[K:\Q]=n$, and let $\xi=\chi_{F/K}$ be the associated quadratic Hecke character. If
$L(\beta,\xi)=0$ with $0<\beta<1$, then
\begin{equation}\label{eq:quadratic-main}
 1-\beta\geq
 \frac1{1370\{\log D_F+2n\log(4n)+12n+1\}}.
\end{equation}
\end{corollary}

\begin{proof}
The identity $\zeta_F(s)=\zeta_K(s)L(s,\xi)$ makes $\beta$ a zero
of $\zeta_F$. Apply Theorem~\ref{thm:zeta-main} in degree $2n$.
\end{proof}

\subsection{Unitary Hecke characters}\label{subsec:main-hecke}
Next, we state the uniform zero-free region for primitive
unitary Hecke characters, using the normalization of
Section~\ref{subsec:notation-hecke}. Section~\ref{subsec:quadratic-hecke}
proves it from the real-zero estimate and classical positivity.

Let $\chi$ be a primitive unitary Hecke character of $K$, with finite
conductor $\ff_\chi$. With the gamma normalization of
Section~\ref{subsec:notation-hecke}, write
\[
 \Lambda(s,\chi)=(D_K\N\ff_\chi)^{s/2}
       \prod_{j=1}^n\GR(s+\mu_j)L(s,\chi),
 \qquad \GR(s)=\pi^{-s/2}\Gamma(s/2).
\]
Here $\Gamma$ is Euler's gamma function, and the $\mu_j$ are the
archimedean gamma parameters recalled in Section~\ref{subsec:notation-hecke}.
Put
\begin{align}
 \HH(\chi,t)&=\log(D_K\N\ff_\chi)
  +\sum_{j=1}^n\log(3+|\mu_j+it|)+4n+1,\label{eq:intro-height}\\
 \HD(\chi,t)&=\HH(\chi,t)+n\log(2n).\notag
\end{align}

\begin{theorem}\label{thm:main}
For every number field $K$ and every primitive unitary Hecke character
$\chi$, the function $L(s,\chi)$ has no zero $s=\sigma+it$ in
\begin{equation}\label{eq:direct-main}
 \sigma>1-\frac1{4110\,\HD(\chi,t)}.
\end{equation}
Imaginary norm twists of the principal character may have their usual pole.
\end{theorem}

The constant $4110$ is absolute; the degree, discriminant, conductor,
infinity type and height enter through $\HD(\chi,t)$.

The passage from real quadratic characters to arbitrary
unitary characters uses classical positivity and imaginary norm twists.
The half-plane theorems
recalled in Section~\ref{subsec:earlier-half-plane}, combined with
classical positivity, imply a stronger region for unitary characters;
Theorem~\ref{thm:main} gives a different proof with explicit
dependence on the field.

\subsection{Earlier arithmetic work and quantitative comparison}\label{subsec:intro-banks}
Next, we review the arithmetic results underlying the
present argument and compare their field dependence with our bounds.
Sections~\ref{subsec:banks-comparison} and~\ref{subsec:fk-comparison}
compare the arithmetic estimates and the numerical conclusions;
Section~\ref{subsec:normal-comparison} justifies the normal-closure deduction.

In the first five items, $\chi$ is a primitive nonprincipal real
Dirichlet character with fundamental discriminant $d$ and conductor
$q=|d|\geq3$. Throughout, $0<\beta<1$.

\emph{OpenAI~\cite{OpenAI}, 1 October 2026.}
\[
 L(\beta,\chi)=0\quad\Longrightarrow\quad
 (1-\beta)\log q\geq c_0>0,
 \qquad c_0\ \text{absolute}.
\]
The interpolation determinant is formed in $\Q(\sqrt d,\sqrt2)$,
where $\Q(\sqrt d)$ corresponds to $\chi$; the fixed quadratic
exception is treated separately.

\emph{Banks~\cite{BanksRat}, 11 October 2026.}
An explicit exposition of OpenAI's rational argument gives
\[
 q\geq10^{10},\quad L(\beta,\chi)=0
 \quad\Longrightarrow\quad(1-\beta)\log q\geq3\times10^{-3}.
\]
The finite computation cited there extends the bound to $q\geq3$.

\emph{Kerr~\cite{Kerr}, 15 October 2026.}
The pigeonhole principle and Masser's zero estimate, in the same
biquadratic field, give
\[
 L(\beta,\chi)=0\quad\Longrightarrow\quad(1-\beta)\log q\gg1.
\]
Kerr's proof takes $|q|$ sufficiently large, which excludes the fixed
field with $d=8$.
The implied constant is absolute. Kerr's argument replaces
OpenAI's interpolation and determinant analysis.

\emph{Green~\cite{Green}, 17--18 October 2026.}
A Gram determinant of monomial derivatives in $\Q(\sqrt d)$ gives,
for sufficiently large fixed even $C$ and sufficiently large $q$,
\[
 X=q^C,\qquad
 \sum_{\substack{p\leq X\\\chi(p)=-1}}\frac{\log p}{p}
 \leq\left(\frac12+O(C^{-1})\right)\log X+O_C(1).
\]

\emph{Barreto~\cite{Barreto}, 19 October 2026.}
A Wronskian proof of row independence in Green's determinant argument
gives, uniformly for $x\geq2$,
\[
 \sum_{\substack{p\leq x\\\chi(p)=-1}}\frac{\log p}{p}
 \leq\frac12\log x+\frac14\log q+\log\log(3x)+O(1),
\]
and consequently
\[
 L(\beta,\chi)=0\quad\Longrightarrow\quad
 (1-\beta)\log q\geq1-O\left(\frac{\log\log(3q)}{\log q}\right).
\]

\emph{Kominers~\cite{Kominers}, 22 October 2026.}
Let $L/\Q$ be finite Galois and $\mathcal C\subset\Gal(L/\Q)$ a
conjugacy class of size $c$. If $L$ contains $2X$ distinct algebraic
integers of house at most $H\geq1$, then
\[
 \sum_{\substack{p\leq X\\\operatorname{Frob}_p=\mathcal C}}
       \frac{\log p}{p}
 \leq c\log H+\log\log(3X)+O(c),\qquad X\geq2,
\]
with an absolute implied constant; ramified primes are omitted.
This yields weighted Chebotarev for fixed $L$ and uniform real-zero
exclusion in the quadratic case.

\emph{Banks~\cite{BanksBase}, first version 22 October 2026, version 2 posted 26 October 2026.}
For a number field $E$ and $\varnothing\ne S\subset\operatorname{Hom}(E,\C)$,
\[
 \begin{gathered}
 \Gamma=\{(\sigma\theta)_{\sigma\in S}:\theta\in\OO_E\},\\
 \mu(\Gamma)=\frac{[E:\Q]}{|S|}
 \qquad\text{\cite[Proposition 4.2 and its proof]{BanksBase}}.
 \end{gathered}
\]
Here $\mu(\Gamma)$ is Masser's invariant, defined in
Theorem~\ref{input:masser}; $\operatorname{Hom}(E,\C)$ denotes the field embeddings.
For Galois $L/k$, Banks' uniform prime-sum estimate is
\eqref{eq:banks-shape}, with degree-dependent errors and thresholds.
Its real-zero consequences have an effective constant $c_{\mathrm B}(k)$:
quadratic extensions of fixed $k$, and Galois extensions of fixed $k$.
Theorem 1.3(ii) also gives an effective Brauer--Siegel lower bound over
Galois extensions of $k$. Version 2 explicitly discusses the independent
work of Frei--Kai and the stronger half-plane results, and compares the
Masser and determinant methods over $\Q$.

\emph{Frei--Kai~\cite{FreiKai}, first version 22 October 2026, version 2 posted 29 October 2026.}
For every fixed number field $K$, their Theorem 1.1 gives
\begin{equation}\label{eq:frei-kai-intro}
 L(\beta,\xi)=0,\quad0<\beta<1,\quad\ff_\xi\ne\OO_K
 \quad\Longrightarrow\quad
 (1-\beta)\log\N\ff_\xi\geq\eps_K>0
\end{equation}
for real Hecke characters, with $\eps_K$ in principle effective but not
made explicit. They extend Kerr's argument using a small generator for
relative quadratic extensions (Proposition 1.2) and a three-coordinate
lattice of rank $4[K:\Q]$ (Lemma 4.2). Their introduction and
\cite[Section 1.1]{BanksBase} record the independence of the two works.
The restriction $\ff_\xi\ne\OO_K$ reflects the use of
$\log\N\ff_\xi$; the finitely many unramified quadratic characters can
be included after replacing this logarithm by $1+\log\N\ff_\xi$ and
adjusting the field-dependent constant.

In the present argument, choose the smallest rational prime $a$ with $\sqrt a\notin K$, and put
$E=K(\sqrt a)$, $d=2n$, $s=d-1$. Let $\iota$ be the nonidentity
$K$-automorphism of $E$; take all embeddings except $\iota$ for $S$,
with weights~\eqref{eq:embedding-weight}. For integers $H_0\geq2$ and
$D\geq2H_0$, equations~\eqref{eq:small-house},
\eqref{eq:exact-monomials}, and~\eqref{eq:fixed-points} give
\[
 \begin{gathered}
 \log\lambda_E\leq\frac2d\log D_E,\qquad
 \frac W{S_1}\leq1+\frac{s-1}{H_0},\\
 p\nmid D_E\quad\Longrightarrow\quad 1-\delta_p\leq\frac{r_K(p)}n.
 \end{gathered}
\]
The notation is defined in Sections~\ref{sec:direct}--\ref{sec:real-zeros}.
The real-zero bias, ramification bound, and cutoff in
Section~\ref{sec:real-zeros}, with cancellation of the normal-closure degree, yield
\[
 \begin{gathered}
 K\text{ arbitrary},\quad\zeta_K(\beta)=0\quad\Longrightarrow\\
 (1-\beta)\{\log D_K+n\log(2n)+6n+1\}\geq\frac1{1370}.
 \end{gathered}
\]
Positivity and norm twists give~\eqref{eq:direct-main}.
The normal-closure comparison below is proved in
Section~\ref{sec:comparison}.

Banks' Corollary 1.2~\cite{BanksBase} states that for each number field $K$ there is an
effective $c_{\mathrm B}(K)>0$ such that
\begin{equation}\label{eq:banks-quadratic}
 (1-\beta)\log D_F\geq c_{\mathrm B}(K)
 \qquad
 \bigl(F/K\text{ quadratic},\ L(\beta,\chi_{F/K})=0,\ 0<\beta<1\bigr).
\end{equation}
Corollary~\ref{cor:quadratic-main} gives a fully displayed alternative.
For its relation to the conductor normalization of Frei--Kai, see
Section~\ref{subsec:fixed-field-comparison}.
For $K\ne\Q$, the conductor--discriminant identity
$D_F=D_K^2\N\ff_\xi$ implies that the right side of
\eqref{eq:banks-quadratic} may be replaced by
\begin{equation}\label{eq:explicit-base-constant}
 c_{\mathrm{exp}}(K)=
 \frac1{1370\left(1+
 \dfrac{2n\log(4n)+12n+1}{2\log D_K}\right)}.
\end{equation}
Indeed, putting $C_n=2n\log(4n)+12n+1$, we have
\[
 (1-\beta)\log D_F\geq
 \frac1{1370(1+C_n/\log D_F)}\geq c_{\mathrm{exp}}(K).
\]
This is an admissible explicit constant, not an upper or lower estimate
for Banks' particular $c_{\mathrm B}(K)$.

Banks' Theorem 1.3~\cite{BanksBase}, with base field $\Q$, gives an absolute effective
$c_{\mathrm B}>0$ for which
\begin{equation}\label{eq:banks-normal}
 (1-\beta)\log D_L\geq c_{\mathrm B}
 \qquad
 \bigl(L/\Q\text{ Galois},\ \zeta_L(\beta)=0,\ 0<\beta<1\bigr).
\end{equation}
Banks' Remark 3.4 also treats almost-normal fields. For an arbitrary
degree-$n$ field $K$, passage to its normal closure gives the consequence
\begin{equation}\label{eq:banks-closure}
 (1-\beta)\log D_K\geq\frac{2c_{\mathrm B}}{n!}.
\end{equation}
Thus \eqref{eq:banks-closure} loses $n!$, whereas
\eqref{eq:degree-shape} loses only $\log(2n)$. This compares the
specified normal-closure deduction, not optimal consequences of
\cite{BanksBase}; no pointwise comparison with its fixed-base constant
is asserted. Deductions from \cite[Theorem 1.5]{BanksBase} and Stark-type
reductions have not been optimized here. This factorial comparison is
not a comparison with Frei--Kai: their fixed-field theorem has no
stated factorial loss. Relative to \cite{FreiKai}, the distinction is
our explicit dependence on the varying field, as detailed in
Sections~\ref{subsec:fixed-field-comparison} and
\ref{subsec:fk-comparison}. For the degree-ten field of
Example~\ref{ex:degree-ten}, with the admissible constant
$c_{\mathrm B}\leq1/4$ used there, the gap in Theorem~\ref{thm:zeta-main}
exceeds the width from \eqref{eq:banks-closure} by a factor greater than
$1071$.

The lower comparison uses rational primes and degree-one primes of $K$,
avoiding the base-field Mertens constant discussed in
\cite[Section 3.2]{BanksBase} and used in \cite[Section 6.1]{FreiKai}.
Exceptional-zero exclusion for real Hecke characters over a fixed field
is prior work of \cite{BanksBase,FreiKai}; the distinction here
is the displayed dependence on the varying field.

\subsection{The arithmetic argument}\label{subsec:strategy}
Finally, we outline the determinant construction of
Section~\ref{sec:direct} and the real-zero comparison of
Section~\ref{sec:real-zeros}. Appendix~\ref{app:constant-audit} collects
the numerical inequalities.

Choose a rational prime $a$ with $\sqrt a\notin K$, and put
$E=K(\sqrt a)$, $d=2n$. The prime can be chosen so that
\[
 2\log D_K\leq\log D_E\leq4\log D_K+n\log8.
\]
Use all embeddings of $E$ except its nonidentity $K$-automorphism.
Masser's zero estimate and the selected-embedding rank calculation
of \cite[Proposition 4.2 and its proof]{BanksBase} give a nonzero evaluation
determinant. Its points lie in $E$, whereas its norm
is taken in the normal closure $M$. The factor $[M:\Q]$ cancels.
Small independent integers and exact monomial sums yield
\[
 \sum_{p\leq X}\delta_p\frac{\log p}{p}
 \leq\left(1-\frac{15}{16d}\right)\log X
       +\frac4d\log D_E+32\log(2d)
 \qquad(X\in\Z,\ X\geq d^2).
\]
The omitted embedding relates $1-\delta_p$ to degree-one primes of $K$.
For a real zero $\beta\in(0,1)$ of $\zeta_K$, put
$\Delta=1-\beta$ and $H=\HD_K(1,0)$, with $1$ the principal character of $K$.
The exact resolvent bound is
\[
 -\frac{\zeta_K'}{\zeta_K}(1+h)
 \leq\frac{\Delta}{h(h+\Delta)}+1+\tfrac12\HH_K(1,0)
 \qquad(0<h\leq1).
\]
The prime-sum comparison and ramification bound
(Section~\ref{subsec:prime-sum-comparison}), with
\[
 X=2^{\lceil176H/\log2\rceil},\qquad h=\frac2{\log X},
\]
give $\Delta H\geq1/1370$, and $H\leq\BK$. Quadratic factorization and positivity then
give the Hecke denominator $3\cdot1370=4110$.

The arithmetic results used here are recalled in Section~\ref{subsec:intro-banks};
the small-integer estimate is \cite[Proposition 1]{Couveignes}.
The quantitative refinement combines evaluation points in $E$, exact
monomial sums, a lower comparison over rational primes, and the exact
real-zero resolvent. Neither the rational zero-exclusion theorem of
\cite{OpenAI,BanksRat} nor a zero-free half-plane theorem is used.

The half-plane results of \cite{CuretonThorner,LiuHecke,Liu26c,Liu26d} give
stronger nonvanishing conclusions (Section~\ref{subsec:earlier-half-plane}).
Together with the fixed-field arithmetic results of
\cite{BanksBase,FreiKai}, these place the present contribution in its
quantitative setting: an alternative arithmetic proof with explicit
dependence on the varying field.
For the earlier fixed-field refinement over $\Q(\sqrt{-3})$ and its
Dirichlet consequences, see \cite{LiuImproved}.

Here is the structure of the paper. Section~\ref{sec:notation} fixes notation and records
rational-prime estimates. Section~\ref{sec:analytic} gives the gamma-factor,
logarithmic-derivative and positivity estimates.
Section~\ref{sec:direct} develops the embedding determinant estimate.
Section~\ref{sec:real-zeros} proves the real-zero bound, including the
auxiliary quadratic extension, ramification bound and cutoff choice.
Section~\ref{sec:hecke} treats unitary Hecke characters, analytic conductors,
imprimitive characters and norm twists. Section~\ref{sec:comparison}
compares the arithmetic estimates with Banks' and Frei--Kai's results
and recalls earlier half-plane theorems. Appendix~\ref{app:constant-audit} collects the
numerical inequalities.

\subsection*{Acknowledgments}

OpenAI Codex (GPT 6.1 Sol Medium-Ultra) and Anthropic Claude
(Opus 5.5 Medium) assisted with drafting, reasoning, checking references, and auditing. The Lean
formalization is in progress, based on OpenAI's accompanying Lean
sources~\cite{LSLean}.

\section{Notation and preliminaries}\label{sec:notation}
In this section, we fix the arithmetic notation, Hecke normalizations,
and elementary prime estimates. Section~\ref{sec:analytic} uses the Hecke
heights, while Sections~\ref{sec:direct}--\ref{sec:real-zeros} use the
house bounds and rational-prime estimates.

For a number field $E$, write $\OO_E$ for its ring of integers,
$D_E$ for its absolute discriminant, and $\zeta_E$ for its Dedekind zeta
function. For a nonzero integral ideal $\mathfrak a\subset\OO_E$,
$\N\mathfrak a=|\OO_E/\mathfrak a|$; the notation $\N_{E/\Q}$ denotes
field norm. The house of $\theta\in E$ is
$\max_{\sigma:E\hookrightarrow\C}|\sigma\theta|$.
Independence of algebraic integers means linear independence over $\Q$.

The letter $p$ denotes a rational prime, and $\pp$ a nonzero prime ideal
of the field under consideration. Frobenius is arithmetic: at an
unramified prime $P$ above $\pp$, $\operatorname{Frob}_P$ induces
$x\mapsto x^{\N\pp}$ on the residue field. The notation
$\operatorname{Frob}_{\pp}$ denotes its conjugacy class.
We write $\mathbf 1_{\mathcal P}$ for the indicator of a condition
$\mathcal P$, and $v_p(m)$ for the exponent of $p$ in a positive integer $m$.
The symbols $O$, $\ll$, $\gg$, and $\asymp$ have their usual meanings
for bounds up to positive multiplicative constants; subscripts specify
permitted dependence. Primes on functions denote differentiation.

\emph{Conventions.} In Sections~\ref{sec:direct}--\ref{sec:real-zeros}
the letter $s$ denotes the number of selected embeddings, $D$ a
polynomial degree, $H_0$ a monomial weight, and $E_p$ a monomial count;
the complex variable does not occur there, and discriminants are always
written with a subscript, as in $D_K$ and $D_E$. In the proofs of
Section~\ref{sec:analytic}, $H$ abbreviates the height
$\HH(\chi,t)$ under consideration.

\subsection{Hecke characters and heights}\label{subsec:notation-hecke}
In this subsection, we fix the gamma factors, norm-twist convention,
and logarithmic heights used in Section~\ref{sec:analytic}.
These normalizations also govern the zero-free regions of
Section~\ref{sec:hecke}.

Let $\chi$ be a primitive unitary Hecke character, with finite conductor
$\ff_\chi$, and put $A_\chi=D_K\N\ff_\chi$. Its Hecke
$L$-function is normalized by
\[
 L(s,\chi)=\prod_{\pp}
 (1-\chi(\pp)(\N\pp)^{-s})^{-1}\qquad(\Rea s>1),
\]
where $\chi(\pp)=0$ for $\pp\mid\ff_\chi$ and
$|\chi(\pp)|=1$ otherwise. The character $1$ is the principal character,
so $L(s,1)=\zeta_K(s)$. We use the ideal-norm convention
\begin{equation}\label{eq:twist}
 \chi_\tau(\mathfrak a)=\chi(\mathfrak a)(\N\mathfrak a)^{-i\tau},
 \qquad L(s,\chi_\tau)=L(s+i\tau,\chi).
\end{equation}
This convention fixes signs independently of idele absolute-value
conventions. Recall Euler's gamma function
\[
 \Gamma(z)=\int_0^\infty e^{-x}x^{z-1}\,dx\qquad(\Rea z>0),
\]
with its meromorphic continuation. We write the completed function
in real gamma factors as
\begin{equation}\label{eq:completion}
 \Lambda(s,\chi)=A_\chi^{s/2}
 \prod_{j=1}^n\GR(s+\mu_j)\,L(s,\chi),
 \qquad \GR(z)=\pi^{-z/2}\Gamma(z/2).
\end{equation}
Normalizing constants independent of $s$, such as powers of $2$ at
complex places, are omitted; they do not affect logarithmic derivatives.
At a real place the parameter is $\epsilon+i\tau_v$ with
$\epsilon\in\{0,1\}$; at a complex place the two parameters are
$|k_v|/2+i\tau_v$ and $|k_v|/2+1+i\tau_v$.
Here $\tau_v\in\R$ is the local spectral parameter, $k_v\in\Z$ is
the angular exponent at a complex place, and $j=1,\ldots,n$ indexes the
real gamma factors. In particular $\Rea\mu_j\geq0$.

\begin{definition}[Explicit logarithmic height]\label{def:height}
For $t\in\R$ define
\begin{equation}\label{eq:height}
 \HH(\chi,t)=\log A_\chi+
 \sum_{j=1}^n\log(3+|\mu_j+it|)+4n+1.
\end{equation}
We will also use the height including the degree term
\begin{equation}\label{eq:inflated-height}
 \HD(\chi,t)=\HH(\chi,t)+n\log(2n).
\end{equation}
For the principal character, $L(s,1)=\zeta_K(s)$, the conductor is
$\OO_K$, and the parameters are $\mu_j\in\{0,1\}$.
\end{definition}
An imaginary
norm twist changes every parameter by $i\tau$ and gives the exact identity
$\HH(\chi_\tau,t)=\HH(\chi,t+\tau)$.
We write $1_\tau$ for the twist of the principal character.
Subscripts on $\HH_E$ and $\HD_E$ specify the base field; they are omitted
when it is clear. In expressions $s=\sigma+it$, both $\sigma$ and $t$ are real.

\subsection{Rational-prime estimates}\label{subsec:rational-primes}
In this subsection, we record the rational-prime estimates used in
Sections~\ref{subsec:small-integers-sieve} and~\ref{subsec:prime-sum-comparison}.
Their explicit constants keep the subsequent comparison uniform in the field.

For $x\geq2$,
\begin{equation}\label{eq:elementary-primes}
 \vartheta(x)=\sum_{p\leq x}\log p\leq4x,
 \qquad \sum_{p\leq x}\frac{\log p}p\geq\log x-6.
\end{equation}
For completeness, the binomial coefficients $\binom{2k}k$ and
$\binom{2k+1}k$ prove the first by induction. For the second put
$N=\lfloor x\rfloor$, use $\log N!\geq N\log N-N$ and
\[
 \log N!\leq N\sum_{p^j\leq N}\frac{\log p}{p^j}.
\]
The contribution from $j\geq2$ is bounded by
$\sum_{k\geq2}\log k/(k(k-1))<4$; this last inequality follows
from $\log(j+1)\leq\log2+\log j$, $\sum j^{-2}<2$, and
$\sum_{j\geq2}(\log j)/j^2<2$ by an integral comparison.
Finally $\log\lfloor x\rfloor\geq\log x-\log2$.

\section{Archimedean estimates and classical positivity}\label{sec:analytic}
In this section, we establish logarithmic-derivative and positivity
estimates using the heights of Section~\ref{subsec:notation-hecke}.
Together with the real-zero bound of Section~\ref{sec:real-zeros}, they
yield the Hecke theorem in Section~\ref{subsec:quadratic-hecke}.
All displayed numerical constants are independent of $K$.

The analytic prerequisites are Hecke's continuation and functional equation,
with the principal norm twists as the only pole cases
\cite[Theorems 5.16 and 5.22]{Poonen}, and the order-one property
\cite[Section 1, pp.~281--282]{Rajan}. To pass from the normalized
characters in the latter source to our convention, put
\[
 \tau_0=\frac1n\sum_{j=1}^n\Ima\mu_j,\qquad
 \chi^0=\chi_{-\tau_0},\qquad
 \sum_j\Ima\mu_j(\chi^0)=0.
\]
The conductor is unchanged, and
\[
 \Lambda(s,\chi)=A_\chi^{-i\tau_0/2}
                    \Lambda(s+i\tau_0,\chi^0).
\]
Thus the function
\[
 \Xi_\chi(s)=
 \begin{cases}
 (s+i\tau)(s+i\tau-1)\Lambda(s,\chi),&\chi=1_\tau,\\
 \Lambda(s,\chi),&\chi\ne1_\tau\text{ for every }\tau\in\R,
 \end{cases}
\]
is entire of order one and satisfies
$\Xi_\chi(s)=w_\chi\overline{\Xi_\chi(1-\overline s)}$,
$|w_\chi|=1$. No uniform growth constant in the order-one assertion is
needed. The behavior of conductors and infinity types under powers is
also recorded in \cite[Section 1]{Rajan}; we do not use its zero-free region.

Boundary nonvanishing follows directly from Euler-product positivity.
Let $\chi^{[2]}$ denote the primitive character inducing $\chi^2$.
If $L(1+it,\chi)=0$ has multiplicity $m\geq1$ and
$\chi^{[2]}\ne1_{-2t}$, then, as $h\downarrow0$,
\[
 \begin{split}
 0&\leq-3\frac{\zeta_K'}{\zeta_K}(1+h)
       -4\Rea\frac{L'}L(1+h+it,\chi)
       -\Rea\frac{L'}L(1+h+2it,\chi^{[2]})\\
  &\leq\frac{3-4m}{h}+O_{\chi,t}(1),
 \end{split}
\]
a contradiction. At a prime ramified for $\chi$, the local coefficient
is at least $3-1=2$, so the primitive square is admissible here.
In the remaining case $\xi=\chi_t$ satisfies $\xi^2=1$ and
$L(1+it,\chi)=L(1,\xi)$. This is a pole if $\xi=1$; otherwise
let $F/K$ be the quadratic class field attached to $\xi$. Its factorization gives
\[
 L(1,\xi)=
 \frac{\operatorname*{Res}_{s=1}\zeta_F(s)}
      {\operatorname*{Res}_{s=1}\zeta_K(s)}>0.
\]
Together with the functional equation and the Euler product, this puts
all zeros of $\Xi_\chi$ in $0<\Rea s<1$. It supplies no open zero-free strip.

\subsection{Gamma factors and logarithmic derivatives}\label{subsec:logder}
In this subsection, we bound the gamma contributions and express
logarithmic derivatives in terms of zeros, with the normalization of
Section~\ref{subsec:notation-hecke}. Section~\ref{subsec:positivity}
uses these estimates to isolate possible real zeros.

\begin{lemma}[Gamma bound]\label{lem:gamma}
For $\Rea z\geq1/2$,
\[
 \Rea\frac{\Gamma'}\Gamma(z)\leq\log(1+|z|)+4.
\]
Consequently, for $1<\sigma\leq2$,
\begin{equation}\label{eq:gamma}
 \frac12\log A_\chi+
 \sum_j\Rea\frac{\GR'}{\GR}(\sigma+it+\mu_j)
 \leq\tfrac12\HH(\chi,t).
\end{equation}
\end{lemma}

\begin{proof}
Write $z=x+iy$, $r=|z|$, and $N=\lceil r\rceil\geq1$.
Put $H_N=\sum_{j=1}^N j^{-1}$ and
$\gamma=\lim_{N\to\infty}(H_N-\log N)$, the Euler--Mascheroni constant.
In the series
\[
 \frac{\Gamma'}\Gamma(z)=-\gamma+
 \sum_{k\geq0}\left(\frac1{k+1}-\frac1{k+z}\right),
\]
the first $N$ summands satisfy
\[
 \sum_{k=0}^{N-1}\left(\frac1{k+1}-\Rea\frac1{k+z}\right)\leq H_N.
\]
For $k\geq N$, use
\[
 \frac1{k+1}-\frac{k+x}{(k+x)^2+y^2}
 =\frac{x-1}{(k+1)(k+x)}+
 \frac{y^2}{(k+x)((k+x)^2+y^2)}.
\]
The sum of the positive parts of the first terms is at most $1$:
if $x>1$, bound it by $(N-1)\sum_{k\geq N}k^{-2}
\leq1-N^{-2}$. The sum of the second terms is at most
$r^2(N^{-3}+(2N^2)^{-1})\leq3/2$.
Since $H_N-\gamma\leq\log N+1$, the stated bound follows.
Apply it to $z=(\sigma+it+\mu_j)/2$ and use
$1+|z|\leq3+|\mu_j+it|$, dropping the negative constant
$-\frac12\log\pi$.
\end{proof}

\begin{lemma}[Logarithmic derivative]\label{lem:logder}
If $\chi$ is not an imaginary norm twist of the principal character,
then, for $1<\sigma\leq2$,
\begin{equation}\label{eq:logder}
 -\Rea\frac{L'}L(\sigma+it,\chi)
 \leq\tfrac12\HH(\chi,t)
 -\sum_\rho\Rea\frac1{\sigma+it-\rho}.
\end{equation}
The sum is over nontrivial zeros $\rho$ of $L(s,\chi)$, namely those in
$0<\Rea\rho<1$, counted with multiplicity; its summands are nonnegative. For $\chi=1_\tau$ one must add
\begin{equation}\label{eq:poles}
 \Rea\left(\frac1{\sigma+i(t+\tau)-1}
             +\frac1{\sigma+i(t+\tau)}\right)
\end{equation}
to the right side.
\end{lemma}

\begin{proof}
Apply Hadamard factorization to the entire function $\Xi_\chi$:
\[
 \Xi_\chi(s)=e^{a+bs}\prod_\rho(1-s/\rho)e^{s/\rho},\qquad
 \frac{\Xi_\chi'}{\Xi_\chi}(s)
   =b+\sum_\rho\left(\frac1{s-\rho}+\frac1\rho\right).
\]
Its order implies $\sum_\rho|\rho|^{-2}<\infty$. Since
$0<\Rea\rho<1$, both real-part sums converge absolutely, locally
uniformly away from zeros. Choose $s_0=1/2+iv$ with
$\Xi_\chi(s_0)\ne0$. The reflected functional equation gives
$\Rea(\Xi_\chi'/\Xi_\chi)(s_0)=0$, while the pairing
$\rho\leftrightarrow1-\overline\rho$ gives
\[
 \sum_\rho\Rea\frac1{s_0-\rho}=0,
 \qquad \Rea b=-\sum_\rho\Rea\frac1\rho.
\]
Zeros on $\Rea\rho=1/2$ contribute zero individually at $s_0$;
choosing $v$ avoids any division by a central zero. Consequently
\[
 \Rea\frac{\Xi_\chi'}{\Xi_\chi}(s)
   =\sum_\rho\Rea\frac1{s-\rho}.
\]
Insert the definition of $\Xi_\chi$ and bound the conductor and gamma
terms by Lemma~\ref{lem:gamma}. For $\chi=1_\tau$, the two linear
factors contribute exactly \eqref{eq:poles}.
\end{proof}

\subsection{Classical positivity}\label{subsec:positivity}
In this subsection, we apply the logarithmic-derivative bounds of
Section~\ref{subsec:logder} to classical positive trigonometric sums.
The resulting estimates, combined with Section~\ref{sec:real-zeros},
prove Theorem~\ref{thm:main} in Section~\ref{subsec:quadratic-hecke}.

The finite conductor of $\chi^{[2]}$ divides $\ff_\chi$; write $\mu_j^{[2]}$ for its
gamma parameters, paired with those of $\chi$ as below. Doubling the local phases
and angular orders, with the real parity reduced modulo two, gives
\begin{equation}\label{eq:height-comparison}
 \HH(1,0)\leq\HH(\chi,t),\qquad
 \HH(\chi^{[2]},2t)\leq2\HH(\chi,t).
\end{equation}
For the first inequality, $|\mu_j+it|\geq\Rea\mu_j$, and the
principal parameters $0$ (real places) and $0,1$ (complex places) are
minimal. For the second, pair the complex gamma parameters in their
natural order and use $3+|\mu_j^{[2]}+2it|\leq
2(3+|\mu_j+it|)$. The added $n\log2$ is absorbed by $4n+1$.

\begin{proposition}[Characters not equivalent to real ones]\label{prop:nonreal}
If $\chi$ is not an imaginary norm twist of a character of order one
or two, then every nontrivial zero $\beta+it$ satisfies
\begin{equation}\label{eq:nonreal}
 (1-\beta)\HH(\chi,t)\geq1/112.
\end{equation}
\end{proposition}

\begin{proof}
Put $H=\HH(\chi,t)$. Neither $\chi$ nor $\chi^{[2]}$ is a norm
character: indeed,
\[
 \chi^2=1_\tau\quad\Longrightarrow\quad
 \xi=\chi_{-\tau/2},\quad \xi^2=1,\quad\chi=\xi_{\tau/2},
\]
contrary to the hypothesis. Here equality of primitive characters is
understood on the idele class group, so it includes the local components
at primes where squaring removes ramification.
Positivity of $3+4\cos\theta+\cos2\theta$
and the Euler products give
\[
 0\leq-3\frac{\zeta_K'}{\zeta_K}(\sigma)
       -4\Rea\frac{L'}L(\sigma+it,\chi)
       -\Rea\frac{L'}L(\sigma+2it,\chi^{[2]}).
\]
At a prime ramified for $\chi$ the middle term vanishes and the local
coefficient is at least $3-1=2$, even if squaring removes ramification.
Thus using the primitive square causes no Euler-factor error.
By Lemma~\ref{lem:logder}, retaining the indicated zero and dropping
the others,
\[
 \frac4{\sigma-\beta}\leq\frac3{\sigma-1}+8H.
\]
Indeed, $H\geq5$ and
\[
 \frac32\HH(1,0)+2H+\frac12\HH(\chi^{[2]},2t)+\frac3\sigma
 \leq\frac92H+3\leq\frac{11}{2}H\leq8H.
\]
Set $\sigma=1+1/(16H)$. Dividing by $H$ yields
$4/(1/16+(1-\beta)H)\leq56$, which is \eqref{eq:nonreal}.
\end{proof}

\begin{proposition}[Real characters away from real zeros]\label{prop:real}
Let $\xi$ be a primitive principal or quadratic character. For every nonreal zero
$\beta+iu$ of $L(s,\xi)$,
\begin{equation}\label{eq:real-off-axis}
 (1-\beta)\HH(\xi,u)>1/1000.
\end{equation}
\end{proposition}

\begin{proof}
Suppose otherwise and set $H=\HH(\xi,u)$,
$\kappa=(1-\beta)H\leq1/1000$, and $b=|u|H>0$.
If $b\leq1/10$, use the pair of conjugate zeros in the logarithmic
derivative at a real point $\sigma=1+1/(4H)$.
The Euler coefficients of $-\zeta_K'/\zeta_K-L'/L(s,\xi)$ are
nonnegative when $\xi$ is quadratic. For $\xi=1$ use
$-\zeta_K'/\zeta_K$ alone. In either case Lemma~\ref{lem:logder}
gives, with $x=1/4+\kappa$,
\[
 \frac{2x}{x^2+b^2}\leq 4+1+H^{-1}\leq6.
\]
But the left side is at least
$2(251/1000)/((251/1000)^2+(1/10)^2)>6$.

If $b\geq1/10$, apply the same three-term positivity as above at
$\sigma=1+1/(100H)$. Now the square character is principal, and
\eqref{eq:height-comparison} with $\xi^{[2]}=1$ gives
$\HH(1,2u)\leq2\HH(\xi,u)$.
The pole at $1+0i$ in its evaluation at $2u$ contributes at most
$H/4$. If $\xi$ itself is principal, its pole evaluated at $u$
contributes at most $4H$. The other pole contributions are at most
$8$, and the gamma/conductor contribution is at most $9H/2$.
Consequently
\[
 \frac4{1/100+\kappa}\leq300+13+4+\tfrac14=\frac{1269}{4}.
\]
The left side is at least $4000/11>1269/4$, a contradiction.
\end{proof}

\section{An embedding determinant estimate}\label{sec:direct}
In this section, we construct the embedding determinant used in
Section~\ref{subsec:small-integers-sieve}. The evaluation points lie in a
possibly nonnormal field $E$, while their selected conjugates and determinant
lie in its normal closure $M$; the degree of $M$ cancels from the comparison.

\subsection{Masser's theorem and selected embeddings}\label{subsec:masser-embedding}
In this subsection, we combine Masser's zero estimate with the
selected-embedding rank calculation. This gives the injectivity needed
to choose a nonzero minor in Section~\ref{subsec:frobenius-determinant}.

\begin{inputthm}[Masser's polynomial zero estimate]\label{input:masser}
Let $d,s\geq1$, and let $v_1,\ldots,v_d\in\C^s$ generate a free abelian group $\Gamma$
of rank $d$. Put
\[
 \mu(\Gamma)=\min_{V\subsetneq\C^s}
 \frac{d-\operatorname{rank}_{\Z}(\Gamma\cap V)}{s-\dim_\C V}.
\]
The minimum ranges over proper complex linear subspaces $V$ of $\C^s$.
For an integer $N\geq2$, if a nonzero polynomial $P$ vanishes at all
$\sum_{j=1}^d u_jv_j$, $0\leq u_j\leq N-1$ integral, then
\begin{equation}\label{eq:masser}
 \deg P\geq\left(\frac{N-1}{s}\right)^{\mu(\Gamma)}.
\end{equation}
\end{inputthm}

This is the polynomial form of \cite[Theorem 1]{Masser}, as used in
\cite[Lemma 6]{Kerr} and \cite[Theorem 4.1]{BanksBase}. It is the
only polynomial zero estimate used below. Its application is
over $\C$, so polynomial coefficients in a larger number field require
no change.

\begin{lemma}[Selected-embedding exponent]\label{lem:embedding}
Let $E/\Q$ have degree $d$, and let $S$ consist of $1\leq s\leq d$ distinct
embeddings $E\hookrightarrow\C$. For independent integers
$\omega_1,\ldots,\omega_d\in E$, the group generated by
$(\sigma\omega_j)_{\sigma\in S}$ has $\mu(\Gamma)=d/s$.
Consequently, for integers $N\geq2$ and $D\geq0$, no nonzero
polynomial of degree at most $D$ vanishes at all
\[
 \left(\sigma\sum_{j=1}^d u_j\omega_j\right)_{\sigma\in S},
 \qquad u_j\in\{0,\ldots,N-1\},
\]
if $D<((N-1)/s)^{d/s}$.
\end{lemma}

This is the selected-embedding calculation in
\cite[Proposition 4.2 and its proof]{BanksBase}. It applies to any
set of embeddings. In the biquadratic setting of
\cite[Lemma 4.2]{FreiKai}, three embeddings over a single fixed embedding
of a degree-$n$ base field give rank $4n$ and $\mu(\Gamma)=4n/3$;
the lower bound there and the choice $V=0$ give equality.
We give Banks' general averaging proof for $E$ and take the normal
closure only when averaging over its Galois group.

\begin{proof}
The embedding map is injective on $E$, so the group has rank $d$.
For a rational subspace $U\subset E$ of dimension $r$, let $u_1,\ldots,u_r$
be a basis. The matrix of all $d$ embeddings of these elements has rank
$r$, by separability. Choose $r$ independent rows, indexed by $B$.

Let $G$ be the Galois group of the normal closure of $E$. It acts
transitively on the $d$ embeddings,
and entrywise automorphisms preserve every row rank. Averaging gives
\[
 \operatorname{rank}(\sigma u_j)_{\sigma\in S,j}
 \geq\frac1{|G|}\sum_{g\in G}|gS\cap B|=\frac{sr}{d}.
\]
For a complex subspace $V$ of dimension $v$, take $U$ to be the rational
span of the preimage of $\Gamma\cap V$. Then
$r=\operatorname{rank}_{\Z}(\Gamma\cap V)$ and its image lies in $V$,
so $r\leq dv/s$. This proves $\mu(\Gamma)\geq d/s$; the subspace
$V=0$ gives the reverse inequality. Now use Theorem~\ref{input:masser}.
\end{proof}

\subsection{Weighted monomial sums}\label{subsec:monomial-sums}
In this subsection, we compute finite weighted monomial sums for the
determinant of Section~\ref{subsec:frobenius-determinant}.
The resulting ratios give the explicit prime-sum constants in
Section~\ref{subsec:small-integers-sieve}.

For $\alpha=(\alpha_1,\ldots,\alpha_s)\in\Z_{\geq0}^s$, write
$|\alpha|=\sum_{i=1}^s\alpha_i$ and
$z^\alpha=\prod_{i=1}^s z_i^{\alpha_i}$.
For integers $H_0\geq2$, $D\geq2H_0$, and $s\geq1$, put
\[
 \mathcal A=\{\alpha\in\Z_{\geq0}^s:
       \alpha_1+H_0(\alpha_2+\cdots+\alpha_s)\leq D\},
 \quad A=|\mathcal A|,
\]
\[
 S_1=\sum_{\alpha\in\mathcal A}\alpha_1,
 \quad W=\sum_{\alpha\in\mathcal A}|\alpha|,
 \quad E_p=\sum_{\alpha\in\mathcal A}\lfloor\alpha_1/p\rfloor.
\]
The following finite sums replace the fixed-dimension asymptotic
monomial estimates in \cite[Lemma 6.1]{BanksBase}; we use them in the prime-sum estimate of
Lemma~\ref{lem:refined-sieve}.
\begin{lemma}[Monomial ratios]\label{lem:monomials}
The following bounds hold without asymptotic error:
\begin{equation}\label{eq:exact-monomials}
 \frac W{S_1}\leq1+\frac{s-1}{H_0},\qquad
 \frac A{S_1}\leq\frac{s+1}{D-H_0}\leq\frac{2(s+1)}D,
 \qquad E_p\geq\frac{S_1}p-A.
\end{equation}
Also $A\leq(D+1)^s$.
\end{lemma}

\begin{proof}
Write $\alpha_1=H_0b_1+r$, $0\leq r<H_0$, and put
$q_r=\lfloor(D-r)/H_0\rfloor$. For fixed $r$ the $s$ coordinates
$b_1,\alpha_2,\ldots,\alpha_s$ run symmetrically over the integer
simplex of sum at most $q_r$. Their means are all $q_r/(s+1)$,
as is seen by adding the coordinate $q_r-b_1-\alpha_2-\cdots-\alpha_s$.

Summing over residues,
write $T$ for the sum of the $b_1$ coordinates and $R\geq0$ for the
sum of the residues. Then $S_1=H_0T+R$ and
$W=S_1+(s-1)T$, giving the first inequality.

In each residue class
the mean of $\alpha_1$ is
$H_0q_r/(s+1)+r\geq(D-H_0)/(s+1)$, proving the second.
The last inequality follows termwise from $\lfloor x\rfloor\geq x-1$.
\end{proof}

\subsection{Frobenius congruences and the determinant}\label{subsec:frobenius-determinant}
In this subsection, we compare the archimedean size and Frobenius
divisibility of a nonzero evaluation determinant. We use the injectivity
of Section~\ref{subsec:masser-embedding} and the monomial sums of
Section~\ref{subsec:monomial-sums}; Section~\ref{subsec:small-integers-sieve}
then specializes the resulting inequality.

Let $E/\Q$ have degree $d\geq2$, let $M$ be its normal closure,
$m=[M:\Q]$, and let $S$ be a set of $s<d$ embeddings of $E$ into
$M$, including its distinguished inclusion. For $p$ unramified in $M$
let $C_p\subset\Gal(M/\Q)$ be the Frobenius class and define
\begin{equation}\label{eq:embedding-weight}
 \delta_p=\frac{|\{g\in C_p:g|_E\in S\}|}{|C_p|}.
\end{equation}
Set $\delta_p=0$ at ramified primes. Write $\lambda_E$ for a house bound for $d$ linearly independent
algebraic integers in $E$. Such integers span $E$ over $\Q$.

One can take $\lambda_E\leq\sqrt{D_E}$.
Let $(r_1,r_2)$ be the signature of $E$, with $r_1$ real embeddings
and $r_2$ conjugate pairs of complex embeddings, and let
$\lambda_1\leq\cdots\leq\lambda_d$ be the successive minima of $\OO_E$
for the house norm: $\lambda_j$ is the least house bound for $j$ independent
algebraic integers. The house unit body has volume
$2^{r_1}\pi^{r_2}$ and $\OO_E$ has covolume
$2^{-r_2}\sqrt{D_E}$. Minkowski's second theorem gives
\[
 \prod_{j=1}^d\lambda_j\leq(2/\pi)^{r_2}\sqrt{D_E}
 \leq\sqrt{D_E}.
\]
Every nonzero algebraic integer has house at least one, by its nonzero
integer norm. Thus the last minimum, and hence a house bound for $d$
independent integers, is at most $\sqrt{D_E}$.

\Needspace{14\baselineskip}
\begin{lemma}[Nonnormal-field determinant comparison]\label{lem:determinant}
Let $H_0\geq2$ and $D\geq2H_0$ be integers, and order
$S=(\sigma_1,\ldots,\sigma_s)$ with $\sigma_1$ the inclusion.
Write $z_\sigma$ for the variable indexed by $\sigma\in S$, and set
$z_i=z_{\sigma_i}$ for $1\leq i\leq s$. Set
\[
 N=1+\left\lceil2s(D+1)^{s/d}\right\rceil,
 \qquad \mathcal R=d\lambda_E N.
\]
Then
\begin{equation}\label{eq:determinant}
 \sum_{\substack{H_0\leq p\leq D\\p\text{ unramified in }M}}
 \delta_p E_p\log p
 \leq W\log\mathcal R+\frac A2\log A.
\end{equation}
The same upper bound holds if the prime sum is restricted to any
smaller cutoff $X\leq D$.
\end{lemma}

We compare the archimedean size and Frobenius divisibility of a
nonzero determinant, following OpenAI~\cite{OpenAI} and the explicit
exposition of Banks~\cite{BanksRat}; related determinant comparisons
appear in \cite{Green,Barreto,Kominers}. The nonzero minor here is supplied
by Masser's estimate and Lemma~\ref{lem:embedding}. The triangular
polynomial substitutions are those of
\cite[Lemma 5.2]{BanksBase}. The quantitative
adaptation here allows the points to lie in $E$ while their selected
conjugates and determinant lie in $M$.

\begin{proof}
Use the points $\theta_{\boldsymbol u}=\sum u_j\omega_j$,
$0\leq u_j<N$, with $\omega_j\in\OO_E$ independent and of house at
most $\lambda_E$. Their selected conjugates have house at most $\mathcal R$.

By Lemma~\ref{lem:embedding}, evaluation on the whole box is injective
on the polynomials spanned by $z^\alpha$, $\alpha\in\mathcal A$:
a nonzero such polynomial has total degree at most $D$, strictly below
$((N-1)/s)^{d/s}\geq2^{d/s}(D+1)>D$.
Thus the $A$ monomial rows have full rank, and we
can select $A$ point columns with nonzero determinant
$\mathcal D\in\OO_M$. Fix these columns once and for all.

Hadamard's inequality at every embedding of $M$ gives
\begin{equation}\label{eq:det-arch}
 \frac1m\log|\N_{M/\Q}\mathcal D|
 \leq W\log\mathcal R+\frac A2\log A.
\end{equation}
Indeed the row indexed by $\alpha$ has length at most
$\sqrt A\,\mathcal R^{|\alpha|}$ at every embedding.

For a fixed embedding $\sigma\in S$, let $Q_{p,\sigma}\subset\OO_M$
be the product of primes $P$ above $p$ for which
$\operatorname{Frob}_P|_E=\sigma$. An empty product is the unit ideal
$\OO_M$. For every $\theta\in\OO_E$, one has
\[
 \theta^p\equiv\sigma(\theta)\pmod{Q_{p,\sigma}},\qquad
 \sum_{\sigma\in S}\log\N Q_{p,\sigma}=m\delta_p\log p.
\]
Let $f_p=[\OO_M/P:\mathbf F_p]$ be the common residue degree of the
primes $P$ above $p$, where $\mathbf F_p=\Z/p\Z$.
The map from primes above $p$ to $C_p$ has constant fiber size
$m/(f_p|C_p|)$, and each prime has norm $p^{f_p}$. The nonunit ideals
$Q_{p,\sigma}$ for distinct pairs are coprime.

For $p\geq H_0$ and fixed $\sigma$, write $\alpha_1=pb+v$ and
replace the monomial row by evaluation of
\[
 z_1^v(z_1^p-z_\sigma)^b z_2^{\alpha_2}\cdots z_s^{\alpha_s}.
\]
For $\sigma\ne\sigma_1$, its $j$th expansion term has first degree
$\alpha_1-pj$ and weighted degree
$\alpha_1+H_0\sum_{i>1}\alpha_i-(p-H_0)j$.
For $\sigma=\sigma_1$ its first degree is $\alpha_1-(p-1)j$.
Thus every term stays in $\mathcal A$, and every nonleading term has
strictly smaller first degree, even at $p=H_0$. This is an integer
unitriangular row change and preserves the selected determinant.

Each pair $(p,\sigma)$ is treated starting from the original matrix;
the changes need not commute, since they all preserve the same $\mathcal D$.
Every entry
of the replacement row lies in $Q_{p,\sigma}^b$. Therefore
$\mathcal D\in Q_{p,\sigma}^{E_p}$. The nonzero integer norm satisfies
\begin{equation}\label{eq:det-adic}
 \frac1m\log|\N_{M/\Q}\mathcal D|
 \geq\sum_{\substack{H_0\leq p\leq D\\p\text{ unramified}}}
          \delta_p E_p\log p.
\end{equation}
Combine \eqref{eq:det-arch} and \eqref{eq:det-adic}. The normal-closure
factor $m$ cancels exactly, without any estimate for its discriminant
or for a spanning set of $M$.
\end{proof}

\section{Real zeros over arbitrary number fields}\label{sec:real-zeros}
In this section, we apply the determinant estimate of Section~\ref{sec:direct}
to an auxiliary quadratic extension and compare the resulting prime sum
with the bias from a real zeta zero. The cutoff in
Section~\ref{subsec:cutoff-optimization} proves Theorem~\ref{thm:zeta-main},
which Section~\ref{sec:hecke} transfers to Hecke characters.

\subsection{Small independent integers and an explicit prime sum}\label{subsec:small-integers-sieve}
In this subsection, we combine small independent algebraic integers with
the determinant estimate of Section~\ref{subsec:frobenius-determinant}
to obtain an explicit prime-sum bound. The polynomial degree and prime
cutoff are chosen separately; Section~\ref{subsec:prime-sum-comparison}
uses the resulting bound.

\begin{lemma}[Small independent integers]\label{lem:small-integers}
For a degree-$d$ number field $E$, one can choose $d$ independent
algebraic integers all of whose conjugates have absolute value at most
$D_E^{2/d}$. Thus one may take
\begin{equation}\label{eq:small-house}
 \log\lambda_E\leq\frac2d\log D_E.
\end{equation}
\end{lemma}

\begin{proof}
This is the explicit small-integer bound of
\cite[Proposition 1]{Couveignes}; we recall its argument to keep constants
visible. Let $\lambda_1\leq\cdots\leq\lambda_d$ be the house-norm
successive minima. Their product is at most $\sqrt{D_E}$ and each is
at least one. For $h=\lfloor d/2\rfloor+1$, therefore,
$\lambda_h^{d-h+1}\leq\prod_j\lambda_j\leq\sqrt{D_E}$,
and $d-h+1\geq d/2$, so $\lambda_h\leq D_E^{1/d}$.

Let $U\subset E$ be the span of $h$
independent integers of this house bound. The products of two elements
from a basis of $U$ span $E$. Otherwise a nonzero rational linear form
$f:E\to\Q$ would vanish on $UU=\{uv:u,v\in U\}$.
Write $E^*=\operatorname{Hom}_{\Q}(E,\Q)$ for the rational dual. The map
\[
 U\longrightarrow E^*,\qquad u\longmapsto[v\longmapsto f(uv)]
\]
is injective, because multiplication by a nonzero field element is
invertible. Its image lies in
$\operatorname{Ann}_{E^*}(U)=\{\ell\in E^*: \ell|_U=0\}$,
which has dimension $d-h<h$, a contradiction.

Select $d$ independent products; their houses are at most $D_E^{2/d}$.
\end{proof}

\begin{lemma}[Refined embedding prime sum]\label{lem:refined-sieve}
Let $E/\Q$ have degree $d\geq2$, let $S$ omit one embedding other
than the identity, and use \eqref{eq:embedding-weight}. Put
$B_E=\log D_E$. For every integer
\[
 X\geq d^2,
\]
one has
\begin{equation}\label{eq:refined-sieve}
 \sum_{p\leq X}\delta_p\frac{\log p}p
 \leq\left(1-\frac{15}{16d}\right)\log X
       +\frac4d B_E+32\log(2d).
\end{equation}
\end{lemma}

\begin{proof}
In the determinant construction choose
\[
 s=d-1,\quad H_0=16d^2,\quad D=16d^2X,
 \quad N=1+\lceil2s(D+1)^{s/d}\rceil.
\]
Use a spanning set from Lemma~\ref{lem:small-integers}, and apply
Lemma~\ref{lem:determinant}, restricted to primes
$H_0\leq p\leq X$. The polynomial degree is still $D$.
Write $\nu=1+(s-1)/H_0$. The first-coordinate degree ratio gives
$\nu s/d\leq1-15/(16d)$.
The floor error is at most
\[
 \frac{2d}{D}\vartheta(X)\leq\frac1{2d}.
\]
The determinant error is at most
\[
 \frac{A}{2S_1}\log A\leq\frac{ds}{D}\log(D+1)\leq\frac14.
\]
Here $D\geq16d^4$ follows from $X\geq d^2$, and
$\log(D+1)\leq\sqrt D$ was used.
The combined errors are at most $1/(2d)+1/4\leq1/2$.

Writing $T=(D+1)^{s/d}\geq1$, we have
\[
 N\leq2sT+2\leq2dT,\qquad
 \log\mathcal R\leq\frac sd\log(D+1)+\log(2d^2)+\frac2d B_E.
\]
Thus the point-height contribution is at most
\[
 \nu\left\{\frac sd\log(D+1)+\log(2d^2)+\frac2d B_E\right\}.
\]
Use $D+1\leq32d^2X$, $\nu\leq2$, and
$\nu s/d\leq1$. Restoring primes below $H_0$ contributes at most
$4(1+\log H_0)$. All terms apart from the displayed leading term
and $4B_E/d$ total at most
$5+23\log2+14\log d\leq24+14\log d\leq32\log(2d)$.
The latter inequality follows already from
$1/2<\log2<7/10$ and $d\geq2$.
\end{proof}

\subsection{An auxiliary quadratic field and degree-one primes}\label{subsec:auxiliary-primes}
In this subsection, we choose the auxiliary quadratic field and relate
the omitted embedding to degree-one primes of $K$.
This converts the weighted prime sum of
Section~\ref{subsec:small-integers-sieve} into the lower comparison used
in Section~\ref{subsec:prime-sum-comparison}.

Let $K/\Q$ have degree $n$. Choose $a$ to be the smallest rational
prime with $\sqrt a\notin K$. Among the first
$\lfloor\log_2 n\rfloor+1$ rational primes such a prime exists:
otherwise $K$ would contain a multiquadratic
field of degree greater than $n$. Bertrand's theorem gives $a\leq2n$.

Set
\begin{equation}\label{eq:auxiliary-E}
 \begin{gathered}
 E=K(\sqrt a),\quad d=2n,\quad B_E=\log D_E,\\
 2\log D_K\leq B_E\leq4\log D_K+n\log8.
 \end{gathered}
\end{equation}
The lower bound is the discriminant tower formula for $E/K$.
For the upper bound, the product of integral bases for $K$ and
$\Q(\sqrt a)$ spans an integral order of $E$, with discriminant
$D_K^2D_{\Q(\sqrt a)}^n$. If $a=2$, the quadratic discriminant is $8$.
Otherwise let $b$ be the prime immediately preceding $a$. Minimality
gives $\Q(\sqrt b)\subset K$, whence
$\log D_K\geq(n/2)\log b$. Bertrand's theorem gives $a<2b$, so
$\log D_{\Q(\sqrt a)}\leq\log(4a)\leq\log8+(2/n)\log D_K$.
This absorbs the auxiliary quadratic discriminant into the original
discriminant and an absolute degree term.
Let $\iota\ne1$ be the $K$-automorphism of $E$, and take for $S$
all $d$ embeddings of $E$ except $\iota$. Thus $s=d-1$ and the
distinguished identity is retained.

\begin{lemma}[Fixed-point comparison]\label{lem:fixed-points}
For $p$ unramified in the normal closure of $E$, let $r_K(p)$ be the
number of degree-one primes of $K$ above $p$. Then
\begin{equation}\label{eq:explicit-delta}
 \delta_p=1-\mathbf 1_{\eta_a(p)=-1}\frac{r_K(p)}n,
 \qquad \eta_a=\chi_{\Q(\sqrt a)/\Q}.
\end{equation}
In particular,
\begin{equation}\label{eq:fixed-points}
 1-\delta_p\leq\frac{r_K(p)}n.
\end{equation}
Consequently, for $X\geq2$,
\begin{equation}\label{eq:lower-delta}
 \sum_{p\leq X}\delta_p\frac{\log p}p
 \geq\log X-6-\frac1n
 \sum_{\N\pp\leq X}\frac{\log\N\pp}{\N\pp}
 -\sum_{p\mid D_E}\frac{\log p}p.
\end{equation}
\end{lemma}

\begin{proof}
If $g|_E=\iota$, then $g|_K=1$. For a uniformly chosen element of
a conjugacy class, the probability of fixing the distinguished embedding
of $K$ is $r_K(p)/n$: average its fixed-point count over the transitive
action on embeddings of $K$.

The restriction of every member of the
class to $\Q(\sqrt a)$ has the same sign $\eta_a(p)$. If this sign
is $-1$, fixing the distinguished embedding of $K$ is exactly the
condition $g|_E=\iota$; if it is $1$, this condition is impossible.
This proves \eqref{eq:explicit-delta} and \eqref{eq:fixed-points}.

Primes unramified in $E$ are unramified in its normal closure, because
the conjugate local extensions and their composita are unramified.
Thus the ramified rational primes divide $D_E$; their mass is bounded
in Lemma~\ref{lem:ramified}. Sum \eqref{eq:fixed-points}, use
\eqref{eq:elementary-primes}, and bound the degree-one prime sum by
the sum over all prime ideals of $K$.
\end{proof}

\subsection{Ramification and the final prime-sum comparison}\label{subsec:prime-sum-comparison}
In this subsection, we bound the ramification contribution and retain the exact
real-zero term in the logarithmic derivative. Combining
Sections~\ref{subsec:small-integers-sieve} and~\ref{subsec:auxiliary-primes}
gives the comparison and error bound used to choose the cutoff in
Section~\ref{subsec:cutoff-optimization}.

\begin{lemma}[Logarithmic ramification bound]\label{lem:ramified}
For a positive integer discriminant $D_E>1$, with $B_E=\log D_E$,
\[
 \sum_{p\mid D_E}\frac{\log p}p\leq5+4\log(2+B_E).
\]
\end{lemma}

\begin{proof}
Split at $Y=\max(2,B_E)$. Partial summation with
$\vartheta(u)\leq4u$ bounds primes at most $Y$ by $4+4\log Y$.
Primes greater than $Y$ contribute at most
$Y^{-1}\sum_{p\mid D_E}\log p\leq B_E/Y\leq1$.
\end{proof}

Throughout Sections~\ref{subsec:prime-sum-comparison}--\ref{subsec:cutoff-optimization}, put
\[
 \Delta=1-\beta,\quad 0<\beta<1,\quad\zeta_K(\beta)=0,\qquad
 L=\log D_K,\quad H=\HD_K(1,0),\quad
 \mathcal A_K=1+\tfrac12\HH_K(1,0).
\]
Choose $E=K(\sqrt a)$ as in~\eqref{eq:auxiliary-E}; put
$d=2n$, $B_E=\log D_E$, and $\alpha_0=15/16$.

\begin{lemma}[Unrounded real-zero term]\label{lem:zeta-bias}
For an integer $X\geq d^2$, put $\ell=\log X$. If $0<u\leq\ell$, then
\begin{equation}\label{eq:zeta-bias}
 \sum_{\N\pp\leq X}\frac{\log\N\pp}{\N\pp}
 \leq e^u\left\{\frac{\Delta\ell^2}{u(u+\Delta\ell)}
                     +\mathcal A_K\right\}.
\end{equation}
Consequently,
\begin{equation}\label{eq:combined-prime-sum}
 \alpha_0\ell\leq
 \frac{2e^u\Delta\ell^2}{u(u+\Delta\ell)}+\mathcal E_E(u),
\end{equation}
where
\begin{equation}\label{eq:cutoff-error}
 \mathcal E_E(u)=4B_E+32d\log(2d)+11d
       +4d\log(2+B_E)+2e^u\mathcal A_K.
\end{equation}
\end{lemma}
\begin{proof}
Take $h=u/\ell\in(0,1]$. Lemma~\ref{lem:logder}, retaining the given zero,
gives
\[
 -\frac{\zeta_K'}{\zeta_K}(1+h)
 \leq\frac1h-\frac1{h+\Delta}+1+\tfrac12\HH_K(1,0)
 =\frac{\Delta}{h(h+\Delta)}+\mathcal A_K.
\]
Here $1<1+h\leq2$, and $1/(1+h)\leq1$ bounds the pole term at zero.
The nonnegative logarithmic-derivative series and
$(\N\pp)^{-h}\geq e^{-u}$ for $\N\pp\leq X$ give~\eqref{eq:zeta-bias}.
Now combine~\eqref{eq:lower-delta}, Lemma~\ref{lem:ramified}, and
Lemma~\ref{lem:refined-sieve}. Since $d/n=2$,
\begin{align*}
 \alpha_0\ell
 &\leq\frac dn\sum_{\N\pp\leq X}\frac{\log\N\pp}{\N\pp}
        +4B_E+32d\log(2d)+6d
        +d\{5+4\log(2+B_E)\}.
\end{align*}
Insert~\eqref{eq:zeta-bias}, retaining the denominator $h(h+\Delta)$.
\end{proof}

\begin{lemma}[A uniform error bound at $u=2$]\label{lem:cutoff-budget}
For the preceding fields,
\begin{equation}\label{eq:cutoff-budget}
 \mathcal E_E(2)\leq80H.
\end{equation}
\end{lemma}
\begin{proof}
The series for $e$ gives
\[
 e\leq\frac{65}{24}+\frac1{100}<\frac{11}{4},\qquad e^2<8.
\]
Indeed the tail starting at $1/5!$ is at most
$(1/120)\sum_{j\geq0}6^{-j}=1/100$.
Since $\log(2+B_E)\leq\log(2d)+B_E/d$,
\[
 \mathcal E_E(2)
 \leq8B_E+36d\log(2d)+11d+8\HH_K(1,0)+16.
\]
Write $U=n\log(2n)$. Using $B_E\leq4L+3n\log2$ and $d=2n$,
\[
 \mathcal E_E(2)
 \leq32L+72U+(96\log2+22)n+8\HH_K(1,0)+16.
\]
Now $H=\HH_K(1,0)+U$ and $\HH_K(1,0)\geq L+4n+1$, so
\begin{align*}
 80H-\mathcal E_E(2)
 &\geq72\HH_K(1,0)-32L+8U-(96\log2+22)n-16\\
 &\geq40L+8U+(266-96\log2)n+56>0.
\end{align*}
\end{proof}

\subsection{Choice of the final prime cutoff}\label{subsec:cutoff-optimization}
In this subsection, we choose the logarithmic-derivative parameter and
an integer prime cutoff in the comparison of
Section~\ref{subsec:prime-sum-comparison}, proving Theorem~\ref{thm:zeta-main}.
We retain the selected embeddings and monomial weights and take $D=16d^2X$;
the logarithmic-derivative parameter is chosen separately from the cutoff.
\begin{proposition}[Real-zero bound in the gamma height]\label{thm:inflated-zeta}
Every real zero $\beta\in(0,1)$ of the Dedekind zeta function of an
arbitrary number field satisfies
\begin{equation}\label{eq:inflated-zeta}
 (1-\beta)\HD_K(1,0)\geq\frac1{1370}.
\end{equation}
\end{proposition}
\begin{proof}
Choose
\[
 k=\left\lceil\frac{176H}{\log2}\right\rceil,
 \qquad X=2^k,\qquad\ell=\log X,\qquad t=\ell/H.
\]
Since $H\geq n\log(2n)+4n+1\geq5$,
\[
 176\leq t\leq176+\frac{\log2}{H}<177,\qquad
 \ell\geq176n\log(2n)>2\log d,\qquad\ell>2.
\]
Thus $X>d^2$ and $u=2$ is admissible in Lemma~\ref{lem:zeta-bias}.
Lemmas~\ref{lem:zeta-bias} and~\ref{lem:cutoff-budget} give
\[
 \alpha_0\ell-80H
 \leq\frac{e^2\Delta\ell^2}{2+\Delta\ell}
 \leq\frac{8\Delta\ell^2}{2+\Delta\ell}.
\]
Putting $y=\Delta H$ and noting $\alpha_0t-80\geq85>0$, we obtain
\begin{equation}\label{eq:rational-gain}
 y\geq\frac{2(\alpha_0t-80)}{t\{(8-\alpha_0)t+80\}}.
\end{equation}
For $176\leq t\leq177$, the right side is at least $1/1370$ precisely when
\[
 P(t)=-113t^2+39820t-3507200\geq0.
\]
Since $P^{\prime\prime}=-226$ and
\[
 P(176)=832,\qquad P(177)=763,
\]
concavity gives $P(t)\geq763>0$ on $[176,177]$.
\end{proof}

\begin{remark}[The cutoff choice]\label{rem:cutoff-scope}
The choices $u=2$ and $176\leq(\log X)/H<177$ give an admissible
constant, without an optimality claim for the parameters or the method.
The $n\log n$ dependence remains.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:zeta-main}]
For the principal character of $K$, the real-gamma parameters are zero
or one. Thus
\[
 \HH_K(1,0)\leq\log D_K+n\log4+4n+1
 \leq\log D_K+6n+1,
 \qquad \HD_K(1,0)\leq\BK.
\]
Apply Proposition~\ref{thm:inflated-zeta}.
\end{proof}

\section{Hecke zero-free regions}\label{sec:hecke}
In this section, we deduce Hecke zero-free regions from the real-zero
bound of Section~\ref{sec:real-zeros} and the positivity estimates of
Section~\ref{sec:analytic}. We then give conductor formulations and
extend the statements to imprimitive characters and real norm twists.

\subsection{Quadratic characters and the general theorem}\label{subsec:quadratic-hecke}
In this subsection, we transfer the real-zero bound of
Section~\ref{subsec:cutoff-optimization} to quadratic Hecke characters
by class-field factorization. Norm twists and the positivity estimates
of Section~\ref{subsec:positivity} then prove Theorem~\ref{thm:main}.

\begin{corollary}[Quadratic characters in the gamma height]\label{cor:inflated-quadratic}
For every primitive quadratic Hecke character of every number field,
\[
 L(\beta,\xi)=0,\quad0<\beta<1
 \quad\Longrightarrow\quad
 (1-\beta)\HD(\xi,0)\geq\frac1{4110}.
\]
\end{corollary}

\begin{proof}
Let $F/K$ be the quadratic class field of the nontrivial order-two
character $\xi$. The conductor--discriminant formula
\cite[Chapter V, Theorem 3.27]{MilneCFT} gives
$\mathfrak d_{F/K}=\ff_\xi$ for the finite conductor, including primes
above $2$. Thus $\log D_F=\log D_K+\log A_\xi$.
The Euler factors give $\zeta_F=\zeta_K L(s,\xi)$, including the
ramified primes. The real-gamma parameters concatenate: a real place
contributes $0,0$ when it splits and $0,1$ when it becomes complex,
while a complex place contributes two copies of $0,1$. Hence
\[
 \HH_F(1,0)=\HH_K(1,0)+\HH_K(\xi,0)-1
 \leq2\HH_K(\xi,0)-1.
\]
The inequality uses $\HH_K(1,0)\leq\HH_K(\xi,0)$: the real
parities of $\xi$ are zero or one, and its complex parameters agree
with those of the principal character.

The extra degree term satisfies
\[
 \HD_F(1,0)\leq2\HD_K(\xi,0)+2n\log2
 \leq3\HD_K(\xi,0).
\]
Apply Proposition~\ref{thm:inflated-zeta} to the zero of $\zeta_F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since $\HD(\chi,t)\geq5$, the proposed region lies in $\Rea s>0$.
The Euler product and boundary nonvanishing recalled in
Section~\ref{sec:analytic} therefore reduce the proof to a nontrivial
zero $\beta+it$ with $0<\beta<1$.
If $\chi$ is not an imaginary norm twist of a real character, apply
Proposition~\ref{prop:nonreal}. Otherwise write $\chi=\xi_\tau$, where
$\xi$ is principal or quadratic, and put $u=t+\tau$. Then
\[
 L(\beta+it,\chi)=L(\beta+iu,\xi),\qquad
 \HD(\chi,t)=\HD(\xi,u).
\]
If $u\ne0$, Proposition~\ref{prop:real} applies. If $u=0$, use
Proposition~\ref{thm:inflated-zeta} for principal $\xi$, and
Corollary~\ref{cor:inflated-quadratic} for quadratic $\xi$.
The respective lower bounds for $(1-\beta)\HD$ are
\[
 \frac1{112},\qquad\frac1{1000},\qquad
 \frac1{1370},\qquad\frac1{4110},
\]
the smallest of which is $1/4110$. This proves the strict
zero-free region in Theorem~\ref{thm:main}.
\end{proof}

\subsection{Finite-order characters and analytic conductors}\label{subsec:finite-conductor}
In this subsection, we reformulate the theorem proved in
Section~\ref{subsec:quadratic-hecke} for finite-order characters and
analytic conductors. We use the conductor and gamma conventions of
Section~\ref{subsec:notation-hecke}.

\begin{corollary}[Finite-order characters]\label{cor:finite}
For a primitive finite-order Hecke character over a degree-$n$ field,
the direct argument gives the zero-free region
\[
 \sigma>1-
 \frac{1}{4110\{\log(D_K\N\ff_\chi)
                 +n\log(4+|t|)+n\log(2n)+4n+1\}}.
\]
Principal poles are allowed. The constants are uniform as $K$ and
$\chi$ vary with this displayed dependence.
\end{corollary}

\begin{proof}
The gamma parameters of a finite-order character are zero or one.
Thus $\HD(\chi,t)$ is at most the height in braces. The height comparison therefore gives the stated region by
Theorem~\ref{thm:main}.
\end{proof}

There is also an explicit coefficient at the height $\HH$, valid
for every degree:
\begin{equation}\label{eq:logarithmic-degree-coefficient}
 L(s,\chi)\ne0\quad\text{if}\quad
 \sigma>1-
 \frac{1}{4110\{1+\tfrac15\log(2n)\}\HH(\chi,t)}.
\end{equation}
Indeed $\HH(\chi,t)\geq n\log3+4n+1\geq5n$, so
$\HD\leq\{1+\tfrac15\log(2n)\}\HH$. The coefficient in \eqref{eq:logarithmic-degree-coefficient}
deteriorates logarithmically with $n$.

In the range $n\log(2n)\leq\HH(\chi,t)$ one can omit the additional degree term
and lose a factor two: the zero-free width is at least
$1/(8220\HH(\chi,t))$. This is an explicit range condition, not a
degree-independent assertion with the height $\HH$ for every field.

For a standard analytic-conductor formulation put
\[
 \mathfrak C(\chi,t)=D_K\N\ff_\chi
       \prod_{j=1}^n(3+|\mu_j+it|).
\]
Set $\mathfrak C^{+}(\chi,t)=(2n)^n\mathfrak C(\chi,t)$.
Since $\log\mathfrak C^{+}\geq n\log3$ and $4n+1\leq5n$,
we have $\HD(\chi,t)\leq6\log\mathfrak C^{+}(\chi,t)$. Thus a simpler,
slightly weaker consequence is
\begin{equation}\label{eq:analytic-conductor-region}
 L(s,\chi)\ne0\quad\text{if}\quad
 \sigma>1-\frac1{24660\,\log\mathfrak C^{+}(\chi,t)},
\end{equation}
with the usual principal poles permitted.

\subsection{Imprimitive characters and real norm twists}\label{subsec:twists}
In this subsection, we extend the regions of
Sections~\ref{subsec:quadratic-hecke}--\ref{subsec:finite-conductor}
to imprimitive characters and real norm twists. The norm convention of
Section~\ref{subsec:notation-hecke} fixes the direction of translation.

For a deleted Euler factor of a unitary character,
\[
 1-\chi(\pp)(\N\pp)^{-s}=0,\quad |\chi(\pp)|=1
 \quad\Longrightarrow\quad\Rea s=0.
\]
Hence deleting Euler factors does not affect the stated regions in
$\Rea s>0$.

For a continuous quasicharacter with primitive unitary part, write
in the ideal-norm convention
\[
 \psi(\mathfrak a)=\chi(\mathfrak a)(\N\mathfrak a)^{-r},
 \qquad r\in\R,\quad\chi\text{ primitive unitary}.
\]
Then
\[
 L(s,\psi)=L(s+r,\chi),\qquad
 \Rea s>1-r-\frac1{4110\,\HD(\chi,\Ima s)}
 \quad\Longrightarrow\quad L(s,\psi)\ne0,
\]
with the translated principal poles permitted. For an imprimitive
unitary part, apply this to its primitive inducing character and restore
the deleted Euler factors. Their zeros translate from $\Rea s=0$
to $\Rea s=-r$, outside the displayed region.

\section{Further comparison with Banks, Frei--Kai and earlier work}\label{sec:comparison}
In this section, we compare the arithmetic argument of
Sections~\ref{sec:direct}--\ref{sec:real-zeros} with Banks' and
Frei--Kai's estimates and with earlier half-plane results. The comparisons distinguish the
explicit field dependence of the present proof from stronger
nonvanishing conclusions obtained by other methods.

\subsection{What follows by normal closure}\label{subsec:normal-comparison}
In this subsection, we justify the normal-closure deduction stated in
Section~\ref{subsec:intro-banks} and compare its degree dependence with
Theorem~\ref{thm:zeta-main}. Lemma~\ref{lem:disc} supplies the required
discriminant estimate, including wild ramification.

\begin{lemma}[Discriminant of a normal closure]\label{lem:disc}
Let $E/\Q$ be a number field, let $L$ be its normal closure, and put
$m=[L:\Q]$. Then
\begin{equation}\label{eq:disc-closure}
 \log D_L\leq\frac m2\log D_E.
\end{equation}
\end{lemma}

This is a standard consequence of the conductor--discriminant formula;
we include the short proof.

\begin{proof}
For a complex representation $W$ of a finite group and a subgroup $J$,
write $W^J=\{w\in W:gw=w\text{ for all }g\in J\}$ and
$\operatorname{codim}W^J=\dim W-\dim W^J$.
Put $G=\Gal(L/\Q)$ and let $V$ be its permutation representation on
the embeddings of $E$ into $L$. This representation is faithful, because
$L$ is the normal closure. For a nontrivial subgroup $J\subset G$ put
$c_J=\dim V-\dim V^J$. If $c_J=1$, the action has precisely one
nontrivial orbit, of size two; faithfulness forces $|J|=2$.
Otherwise $c_J\geq2$. In either case
\[
 1-|J|^{-1}\leq\tfrac12 c_J.
\]
For the regular representation $R_G$, therefore,
\[
 \operatorname{codim}R_G^J=m(1-|J|^{-1})
 \leq \tfrac m2\operatorname{codim}V^J.
\]
It also holds for $J=\{1\}$. For a decomposition group at $p$ with
lower ramification groups $G_i$ ($G_0$ is inertia), let $a_p(W)$ be
the exponent of $p$ in the Artin conductor of a complex representation
$W$ of $G$. The local conductor formula is
\[
 a_p(W)=\sum_{i\geq0}\frac{|G_i|}{|G_0|}
                   \operatorname{codim}W^{G_i}.
\]
Apply the preceding inequality to each $G_i$. These weights are
nonnegative, including the wild groups, so
$a_p(R_G)\leq(m/2)a_p(V)$. The conductor-discriminant identities are
$a_p(R_G)=v_p(D_L)$ and $a_p(V)=v_p(D_E)$. Summing against $\log p$
proves the assertion, including wild ramification.
\end{proof}

\begin{proof}[Proof of \eqref{eq:banks-closure}]
Let $M$ be the normal closure of $K$, and put $m=[M:\Q]\leq n!$.
Since $M/K$ is Galois, the Aramata--Brauer theorem \cite{Brauer} makes
$\zeta_M/\zeta_K$ entire. A real zero $\beta\in(0,1)$ of $\zeta_K$
is therefore a zero of $\zeta_M$. Apply \eqref{eq:banks-normal} and
Lemma~\ref{lem:disc}:
\[
 c_{\mathrm B}\leq(1-\beta)\log D_M
 \leq\frac m2(1-\beta)\log D_K.
\]
Consequently
\[
 (1-\beta)\log D_K\geq\frac{2c_{\mathrm B}}m
 \geq\frac{2c_{\mathrm B}}{n!},
\]
as asserted.
\end{proof}

For $K\ne\Q$, the two general guarantees are
\[
 \begin{array}{ll}
 \text{Normal-closure deduction:}&
 (1-\beta)\log D_K\geq2c_{\mathrm B}/n!,\\[3pt]
 \text{Theorem~\ref{thm:zeta-main}:}&
 (1-\beta)\log D_K\geq
 \displaystyle\frac1{1370\left(1+
 \dfrac{n\log(2n)+6n+1}{\log D_K}\right)}.
 \end{array}
\]
For normal or almost-normal $K$, Banks already gives the stronger shape
$c/\log D_K$. For general $K$ the comparison above concerns degree
dependence, not pointwise numerical superiority. It neither bounds
Banks' fixed-field constant nor excludes a better deduction from the same
arithmetic estimates. In particular, the $n!$ saving here is against
\eqref{eq:banks-closure}, the specified deduction from Banks through
the normal closure. Frei--Kai's Theorem 1.1 is a fixed-base-field
quadratic-character statement with an unspecified field-dependent
constant, not a theorem with an $n!$ denominator. No factorial saving
over their stated bound is established.

\begin{example}\label{ex:degree-ten}
Let $K=\Q[x]/(x^{10}-x-1)$, and let $M$ be its normal closure. The
polynomial $f=x^{10}-x-1$ is irreducible modulo $17$, hence over $\Q$.
For an explicit finite-field check, in $\mathbf F_{17}[x]$ one has
\[
 x^{17^{10}}\equiv x\pmod f,\qquad
 \gcd(f,x^{17^2}-x)=\gcd(f,x^{17^5}-x)=1.
\]
Since the prime divisors of $10$ are $2$ and $5$, these are the conditions
of the irreducibility criterion in degree $10$. The polynomial has discriminant
$10^{10}+9^9=10387420489=173\cdot60042893$, which is squarefree; hence
it equals $D_K$. Osada's theorem \cite[Corollary 3]{Osada} on $x^n-x-1$ gives the Galois
group, where $S_{10}$ denotes the symmetric group on ten letters. Thus
\[
 [K:\Q]=10,\qquad D_K=10387420489,\qquad
 \Gal(M/\Q)\simeq S_{10},\qquad [M:\Q]=10!.
\]
Theorem~\ref{thm:zeta-main} gives the real-zero gap
\[
 w_{\mathrm{arith}}=
 \frac1{1370\{\log D_K+10\log20+61\}}
 \approx6.40168\times10^{-6}.
\]
For the admissible normal-field constant furnished by
\cite[equation (3.3)]{BanksBase}, one has $c_{\mathrm B}\leq1/4$.
The specified normal-closure deduction therefore gives the width
\[
 w_{\mathrm{cl}}=\frac{2c_{\mathrm B}}{10!\log D_K}
 \leq\frac1{2\cdot10!\log D_K}
 \approx5.97413\times10^{-9}.
\]
For the same $c_{\mathrm B}$, Banks' direct width on $M$ is
\[
 w_{\mathrm{Banks}}=\frac{c_{\mathrm B}}{\log D_M}.
\]
The discriminant tower formula for $M/K$ gives
\[
 D_M=D_K^{[M:K]}\N_{K/\Q}\mathfrak d_{M/K}
 \geq D_K^{10!/10},
\]
where $\mathfrak d_{M/K}$ is the relative discriminant ideal. Hence
\[
 w_{\mathrm{Banks}}\leq\frac{10c_{\mathrm B}}{10!\log D_K}
 =5w_{\mathrm{cl}}.
\]
Consequently,
\[
 w_{\mathrm{arith}}>1071w_{\mathrm{cl}}
 \geq\frac{1071}{5}w_{\mathrm{Banks}}
 =214.2\,w_{\mathrm{Banks}}.
\]
In particular, $w_{\mathrm{arith}}>214.2\,w_{\mathrm{Banks}}$.
This compares with Banks' normal-field theorem applied to $M$, using
the same admissible constant $c_{\mathrm B}$; it does not compare with
Banks' undetermined fixed-base constant $c_{\mathrm B}(K)$ or assert the
existence of a real zero.
\end{example}

\subsection{Fixed-field results of Banks and Frei--Kai}\label{subsec:fixed-field-comparison}
In this subsection, we relate the fixed-field theorems of Banks and
Frei--Kai to each other and to the explicit bound of
Corollary~\ref{cor:quadratic-main}.

Let $F/K$ be quadratic, $[K:\Q]=n$, and let $\xi=\chi_{F/K}$ have finite
conductor $\ff_\xi$. Let $\beta\in(0,1)$ be a zero of $L(s,\xi)$.
The conductor--discriminant formula gives
\begin{equation}\label{eq:comparison-conductor-discriminant}
 D_F=D_K^2\N\ff_\xi,\qquad
 \log D_F=2\log D_K+\log\N\ff_\xi.
\end{equation}
Thus the real-zero bounds of \cite[Corollary 1.2]{BanksBase} and
\cite[Theorem 1.1]{FreiKai} have the same fixed-field content, with
different normalizations. More precisely, if $\N\ff_\xi>1$, then
\begin{align*}
 (1-\beta)\log D_F\geq c_{\mathrm B}(K)
 &\ \Longrightarrow\
 (1-\beta)\log\N\ff_\xi
 \geq\frac{c_{\mathrm B}(K)}
 {1+2\log D_K/\log2},\\
 (1-\beta)\log\N\ff_\xi\geq\eps_K
 &\ \Longrightarrow\
 (1-\beta)\log D_F\geq\eps_K.
\end{align*}
For the first implication, use $\log\N\ff_\xi\geq\log2$.
The unramified quadratic characters form a finite set, and
$L(1,\xi)\ne0$; decreasing the constant includes them in the
discriminant formulation. Neither fixed-field statement displays a
uniform lower bound for its constant as $K$ varies.

Our quadratic consequence has the explicit form
\begin{equation}\label{eq:comparison-explicit-conductor}
 1-\beta\geq
 \frac1{1370\{\log\N\ff_\xi+2\log D_K+C_n\}},\qquad
 C_n=2n\log(4n)+12n+1.
\end{equation}
In particular, for $\N\ff_\xi>1$, an admissible fully explicit constant
in the normalization of \eqref{eq:frei-kai-intro} is
\begin{equation}\label{eq:explicit-fk-constant}
 \eps_{\mathrm{exp}}(K)=
 \frac1{1370\{1+(2\log D_K+C_n)/\log2\}}.
\end{equation}
This follows by multiplying \eqref{eq:comparison-explicit-conductor}
by $\log\N\ff_\xi$ and using $\log\N\ff_\xi\geq\log2$.
Equation~\eqref{eq:comparison-explicit-conductor} also covers
$\ff_\xi=\OO_K$. The constant in \eqref{eq:explicit-fk-constant} is an
admissible choice furnished by our proof, not an estimate for the
particular constants in \cite{BanksBase,FreiKai}.

The arithmetic ingredients are closely related. Frei--Kai's
Proposition 1.2 supplies a generator $\alpha\in\OO_F$ with
\[
 F=K(\alpha),\qquad \alpha^2\in\OO_K,\qquad
 [\OO_F:\OO_K[\alpha]]\ll_K1,\qquad
 \max_{\sigma:F\hookrightarrow\C}|\sigma\alpha|
 \ll_K(\N\ff_\xi)^{1/(2n)}.
\]
For sufficiently large conductor depending on $K$, they adjoin a fixed
quadratic extension $E_0/K$ distinct from $F/K$ and apply Masser's theorem
to three coordinates of the biquadratic extension $FE_0/K$;
their Lemma 4.2 gives $\mu(\Gamma)\geq4n/3$. The bounded-conductor cases,
including $F=E_0$, are treated separately in \cite[Section 6.1]{FreiKai}.
Banks uses a cyclotomic auxiliary extension in Theorem 1.1 to obtain,
for each $\eps>0$,
\[
 \sum_{\substack{\N\pp\leq X\\\xi(\pp)=-1}}
 \frac{\log\N\pp}{\N\pp}
 \leq\left(\frac12+\eps\right)\log X+O_{K,\eps,C}(1),
 \qquad X=D_F^C,\quad C\geq C_0(\eps),
\]
where $C_0(\eps)$ is independent of $K$. The proof uses a relative
small-integer estimate (Lemma 2.1) and the general selected-embedding
calculation (Proposition 4.2).
Both real-zero deductions use prime-ideal mass over the base field;
see \cite[Section 3.2]{BanksBase} and \cite[Section 6.1]{FreiKai}.
The proof here instead uses the absolute small-integer bound
of \cite[Proposition 1]{Couveignes}, the general selected-embedding
calculation of Banks, exact monomial ratios and rational-prime mass.
It does not require the relative generator of Frei--Kai or a
field-dependent Mertens constant.

Banks also treats Galois extensions $L/K$ of a fixed field
$K$, with $L\ne\Q$. Theorem 1.3 there gives an effectively computable
$c(K)>0$ such that
\begin{align*}
 \zeta_L(\beta)=0,\quad0<\beta<1
 &\ \Longrightarrow\quad (1-\beta)\log D_L\geq c(K),\\
 h_LR_L&\geq
 \frac{c(K)D_L^{1/2}}{(2\pi)^{[L:\Q]}\log D_L},
\end{align*}
where $h_L$ and $R_L$ are the class number and regulator.
For almost-normal base fields, Banks' Remark 3.4 gives an absolute constant.
These results and the fixed-field Hecke result of Frei--Kai are prior
arithmetic conclusions. Theorems~\ref{thm:zeta-main} and~\ref{thm:main}
give displayed constants for arbitrary varying fields, including
nonnormal fields, and, in the latter theorem, explicit archimedean and
height dependence for all primitive unitary characters. The comparison
does not assert numerical superiority to the fixed-field constants of
either paper, or an improvement of Banks' Brauer--Siegel theorem.

\subsection{Comparison with Banks}\label{subsec:banks-comparison}
In this subsection, we compare Banks' Theorem 1.5 and Remark 7.1~\cite{BanksBase} with the
construction of Section~\ref{sec:direct} and the prime sum of
Section~\ref{subsec:small-integers-sieve}. We distinguish the
normal-closure deduction of Section~\ref{subsec:normal-comparison}
from Banks' direct results and give a quadratic example in which Banks'
explicit bound is stronger.

With $L/k$ and $H_0$ in place of Banks' $K/k$ and $H$, let $L/k$ be Galois
with group $G$, let
$1\in S\subset G$, and let $\lambda_L$ bound a set of independent
integers spanning $L$. For a prime $\pp$ of $k$ unramified in $L$,
put $\delta_{\pp}=|S\cap C_{\pp}|/|C_{\pp}|$, where $C_{\pp}$ is its
Frobenius class in $G$; set $\delta_{\pp}=0$ at ramified primes.
For an integer $H_0\geq2$, Banks' Theorem 1.5 gives
\begin{align}\label{eq:banks-shape}
 \sum_{\N\pp\leq X}\delta_{\pp}\frac{\log\N\pp}{\N\pp}
 &\leq\left(1+\frac{|S|-1}{H_0}\right)
 \left(\frac{|S|}{|G|}\log X+[k:\Q]\log\lambda_L\right)
 +O_{[L:\Q],H_0}(1),
\end{align}
for
\[
 X\geq\max\{X_0([L:\Q],H_0),(\log D_L)^{[L:\Q]}\}.
\]
Here $X_0([L:\Q],H_0)$ is a threshold depending only on the displayed
parameters. This is a uniform arithmetic estimate with degree-dependent
errors and thresholds. The proof of Banks' Proposition 4.2 also treats
arbitrary selected embeddings of a possibly nonnormal field.

Banks also records a determinant alternative to
\eqref{eq:banks-shape}. For $L/k$ Galois, $n_k=[k:\Q]$, and a conjugacy
class $\mathcal C\subset G$ of size $c$, Banks' Remark 7.1 extends the
Kominers argument to give
\[
 \sum_{\substack{\N\pp\leq X\\\operatorname{Frob}_{\pp}=\mathcal C}}
 \frac{\log\N\pp}{\N\pp}
 \leq\frac c{|G|}\left(\log X+\frac12\log D_L\right)
 +O\!\left(cn_k+n_k\log\log(3X)\right),\qquad X\geq2,
\]
with ramified primes omitted. This has the exact density coefficient,
requires no identity-class hypothesis and no discriminant-dependent
threshold, and gives Banks' quadratic prime-sum conclusion with $L=F$
in place of the cyclotomic auxiliary extension. The determinant argument
here should therefore be compared with this alternative as well as with
Theorem 1.5. We make no numerical-superiority claim over the bound in
\cite[Remark 7.1]{BanksBase}.

Here Lemma~\ref{lem:determinant} uses small independent integers of $E$,
not of its normal closure $M$. The exact ratios
\eqref{eq:exact-monomials}, the bound
$\lambda_E\leq D_E^{2/d}$, and the separate choices
$H_0=16d^2$, $D=16d^2X$ give
\[
 \sum_{p\leq X}\delta_p\frac{\log p}{p}
 \leq\left(1-\frac{15}{16d}\right)\log X
       +\frac4d\log D_E+32\log(2d),\qquad X\in\Z,\quad X\geq d^2.
\]
The lower comparison in Section~\ref{sec:real-zeros} uses
$1-\delta_p\leq r_K(p)/n$ for $p\nmid D_E$, together with
rational-prime mass and the separate ramification bound. No Mertens
constant of $K$ enters.

These estimates display the dependence on the varying field.
The determinant comparison follows \cite{OpenAI,BanksRat};
its injectivity step uses Masser's theorem as in \cite{Kerr} and
the selected-embedding calculation of \cite{BanksBase}.

The normal-closure comparison of Section~\ref{subsec:normal-comparison}
uses two successive lower bounds. For $K\ne\Q$, with normal closure $M$
and $m=[M:\Q]$, they are
\[
 1-\beta\geq\frac{c_{\mathrm B}}{\log D_M}
 \geq\frac{2c_{\mathrm B}}{m\log D_K}.
\]
The width $w_{\mathrm{cl}}$ in Example~\ref{ex:degree-ten} is the last
expression. The discriminant estimate in Lemma~\ref{lem:disc} may be
strict, so this width need not equal the bound obtained from the actual
value of $D_M$. The discriminant tower formula supplies the reverse
comparison $w_{\mathrm{Banks}}\leq5w_{\mathrm{cl}}$ in that degree-ten
example, proving $w_{\mathrm{arith}}>214.2\,w_{\mathrm{Banks}}$ for the
same admissible $c_{\mathrm B}$. This does not assert optimality of that
constant or compare with every possible consequence of Banks' results.

Banks also gives direct real-zero bounds for quadratic extensions $F/k$
and Galois extensions $L/k$ of a fixed number field $k$
\cite[Corollary 1.2 and Theorem 1.3]{BanksBase}, with effective constants
depending on $k$. Neither assertion requires passing to the normal closure
over $\Q$. In particular, for $L/\Q$ Galois, \eqref{eq:banks-normal}
gives
\[
 1-\beta\geq\frac{c_{\mathrm B}}{\log D_L},
\]
without the additional degree term in Theorem~\ref{thm:zeta-main}.
For almost-normal fields, see \cite[Remark 3.4]{BanksBase}.
A numerical comparison requires evaluated constants. Banks' earlier
rational result gives the following explicit example.

\begin{example}[A quadratic family with a stronger Banks bound]
\label{ex:banks-quadratic}
Let $\chi$ be a primitive nonprincipal real Dirichlet character of conductor
$q\geq10^{10}$, and let $F$ be its associated quadratic field, so $D_F=q$.
Since $\zeta_F=\zeta_\Q L(s,\chi)$ and $\zeta_\Q$ has no real zero in
$(0,1)$, every real zero $\beta\in(0,1)$ of $\zeta_F$ is a zero of
$L(s,\chi)$. Banks' explicit theorem \cite[Theorem 1.1]{BanksRat} and
Theorem~\ref{thm:zeta-main} give, respectively,
\[
 w_{\mathrm{Banks}}=\frac{3}{1000\log q},\qquad
 w_{\mathrm{arith}}=\frac{1}{1370\{\log q+2\log4+13\}}.
\]
Thus
\[
 \frac{w_{\mathrm{Banks}}}{w_{\mathrm{arith}}}
 =\frac{411}{100}\left(1+\frac{2\log4+13}{\log q}\right)
 >\frac{411}{100}=4.11.
\]
Banks' bound is therefore numerically stronger in this family.
With the finite computation cited in \cite[Theorem 1.1]{BanksRat},
the same comparison holds for every $q\geq3$.
\end{example}

\subsection{Comparison with Frei--Kai}\label{subsec:fk-comparison}
In this subsection, we compare the arithmetic method of \cite{FreiKai}
with ours and specify which numerical comparisons are made. The
fixed-field result and conductor normalization were compared in
Section~\ref{subsec:fixed-field-comparison}.

Frei--Kai~\cite{FreiKai} follow Kerr's simple-vanishing and pigeonhole method,
using Masser's theorem, a relative small generator and a fixed
biquadratic auxiliary extension as qualified in
Section~\ref{subsec:fixed-field-comparison}. Their Lemmas 4.3 and 5.4
compare a lower bound for the degree of a vanishing polynomial with a
polynomial constructed from excess inert-prime mass; their Section 6.1
obtains that excess from a hypothetical real zero and base-field
Mertens' theorem. They do not state the general conjugacy-class estimate
\eqref{eq:banks-shape} or the determinant alternative discussed in
Section~\ref{subsec:banks-comparison}.
For $F/K$ quadratic, $n=[K:\Q]$, $\xi=\chi_{F/K}$, and
$L(\beta,\xi)=0$ with $0<\beta<1$, the two papers give
\[
 \begin{array}{ll}
 \text{Banks, Corollary 1.2:}&
 (1-\beta)\log(D_K^2\N\ff_\xi)\geq c_{\mathrm B}(K),\\[3pt]
 \text{Frei--Kai, Theorem 1.1:}&
 (1-\beta)\log\N\ff_\xi\geq\eps_K,
 \quad\N\ff_\xi>1.
 \end{array}
\]
These have equivalent fixed-field exceptional-zero content after the
constant conversion and finite unramified case in
Section~\ref{subsec:fixed-field-comparison}. They are not identical
numerical bounds: neither paper evaluates its own fixed-field
constant, and no equality between their constants is asserted.
Banks additionally treats Galois extensions and effective
Brauer--Siegel bounds. Their common method is the Kerr--Masser
polynomial argument; their auxiliary extensions and lattice calculations
differ. Our proof uses a nonzero evaluation determinant after the
Masser injectivity step.

Neither Example~\ref{ex:degree-ten} nor Example~\ref{ex:banks-quadratic}
establishes a larger numerical zero-free width than Frei--Kai's theorem. On their common
quadratic-character domain, let $q=\N\ff_\xi>1$ and
$C_n=2n\log(4n)+12n+1$. The two widths are
\[
 w_{\mathrm{arith}}=
 \frac1{1370\{\log q+2\log D_K+C_n\}},\qquad
 w_{\mathrm{FK}}=\frac{\eps_K}{\log q}.
\]
For a specified admissible constant $\eps_K$, one would have
\[
 w_{\mathrm{arith}}>w_{\mathrm{FK}}
 \quad\Longleftrightarrow\quad
 \eps_K<\frac{\log q}{1370\{\log q+2\log D_K+C_n\}}.
\]
Frei--Kai do not evaluate $\eps_K$, so their stated result does not
supply the numerical comparison needed to verify this condition.
An admissible constant can always be decreased; comparison with an
arbitrarily weakened choice would not establish an improvement over
their result. Our explicit constant
\eqref{eq:explicit-fk-constant} is instead a quantitative refinement
of the field dependence, with no asserted ordering of the unspecified
constants. Example~\ref{ex:degree-ten} concerns the Dedekind zeta
function of a nonnormal field and Banks' specified normal-closure
route; it does not compare widths for the quadratic-character family
of Frei--Kai.

\subsection{Earlier half-plane results}\label{subsec:earlier-half-plane}
In this subsection, we recall some earlier half-plane results and compare
their consequences with the regions of Section~\ref{sec:hecke}. The list is by no means complete. 
These results are not used in the arithmetic proof of
Sections~\ref{sec:direct}--\ref{sec:real-zeros}. For some historical
discussion, see \cite[Section 1.4]{Liu26c}.

OpenAI's cubic-theta argument~\cite{QRH} gives
\[
 L_F(s,\eta)\ne0\quad(\Rea s>7/8),\qquad
 F=\Q(\sqrt{-3}),
\]
for every finite-order Hecke character $\eta$ of $F$, and the same
half-plane for every Dirichlet $L$-function, with principal poles
permitted. Its shorter argument~\cite{QRHshort} gives the boundary
$11/12$ in these families. These analytic half-plane arguments are
distinct from the interpolation-determinant exclusion argument
of~\cite{OpenAI}.

Varying the length parameters in the cubic-theta comparison, the
first version of \cite{LiuImproved} gives
\[
 B_{\rm r}=\frac{34999}{40000}=0.874975,\qquad
 B_{\rm alg}=\frac{1507-2\sqrt{921}}{1653}
             =0.874957069799\ldots.
\]
Mermet~\cite{Mermet26} and Wei~\cite{Wei26} report
$0.8749570698$. Chakhkiev~\cite{Chakhkiev26} reports the conditional boundary $10937/12500=0.87496$ under the
analytic estimates specified there. Varying the moment parameter as
well, the second version of \cite[Theorem 27.1]{LiuImproved} gives
\[
 B_{\rm new}=0.874957019420098946\ldots.
\]
Xu and Sang~\cite{XS26} use an amplified average for the reflected
numerator, obtaining $B_{\rm XS}=8748867/10^7=0.8748867$ from the
analytic estimates of~\cite{QRH}. Newton~\cite[Introduction, pp.~1--4]{Newton26} gives the
certified comparison boundary
$B_{\rm N}=43744332481/50000000000=0.87488664962$ under the analytic
hypotheses and parameter restrictions stated there. All these
refinements concern the Eisenstein field and the corresponding
Dirichlet family; that setting alone does not imply a theorem
over arbitrary number fields.

For arbitrary number fields, Cureton--Thorner
\cite[Theorem 1.1 and Corollary 1.2]{CuretonThorner} give
nonvanishing in $\Rea s>31/32$ for Dedekind zeta functions and
finite-order Hecke $L$-functions, wherever holomorphic.
Following the amplified comparison of \cite{XS26} and the
general-field argument of \cite{CuretonThorner},
the author~\cite[Theorem 17.1]{LiuHecke} obtains the uniform boundary
\[
 B_\flat=0.874886647039964\ldots,\qquad
 133488B_\flat^4-376596B_\flat^3+384534B_\flat^2
                 -167541B_\flat+26231=0.
\]
The general-field metaplectic argument is carried out over
$K(\zeta_{12})$, where $\zeta_{12}=e^{2\pi i/12}$, and then descended
to $K$ by class-field factorization.

The subsequent refinement~\cite[Theorem 1.1]{Liu26c} gives, for every
finite-order Hecke character over every number field,
\begin{equation}\label{eq:earlier-best-half-plane}
 L_K(s,\chi)\ne0\quad(\Rea s>B_{\rm tw}),\qquad
 B_{\rm tw}=0.87405850379185900499\ldots,
\end{equation}
with the principal pole permitted. An amplified Gauss norm and contour
displacement, with an iteration of the character-counting estimate,
first give $B_*=0.87446830769353045955\ldots$
\cite[Theorem 9.2]{Liu26c}. Permitting complete prime removal with a
positive length excess enlarges the norm and gives
$B_{\rm ex}=0.87407284766682790777\ldots$
\cite[Theorem 1.2]{Liu26c}. Selected unit primes entering the Gauss
sums as a moving cubic character then give $B_{\rm tw}$.

The selected character-sum estimates and finite moment inductions of
Bebel, ArviFoxy, Sil and collaborators are extended from Dirichlet
characters to ideal characters in \cite{Liu26d} (for these sources and
the same limiting boundary in the Dirichlet family, see
\cite[Section 1.3]{Liu26d}). Theorem 1.1 there gives, for every finite-order Hecke character over every number field,
\begin{equation}\label{eq:selected-moment-half-plane}
 L_K(s,\chi)\ne0\quad(\Rea s>B_2),\qquad
 B_2=\frac{777-\sqrt{1081}}{852}=0.873381966613207519929\ldots,
\end{equation}
with the principal pole permitted; here
$1278B_2^2-2331B_2+1061=0$. Its proof uses
the ordinary moment of \cite[Theorem 4.9]{Liu26d} for smooth sums
$S_{n_1,1},S_{n_2,2}$ and a product $Q$ of sufficiently fine original
prime factors of total length $z$. With $d=n_1+n_2$, two finite
inductions improve the length condition as
\[
 d+6\kappa_1z\le M\quad\longrightarrow\quad
 d+3z\le M\quad\longrightarrow\quad d+2z\le M,
 \qquad \kappa_1=0.749774.
\]
The larger prime length improves both the zero-detector count and the
averaged numerator of the cubic-theta comparison, and displacing the
numerator contour adds a second saving. By
\cite[Theorem 6.9]{Liu26d}, $B_2$ is the exact infimum of the
boundaries supplied by this comparison system. The uniform boundaries
therefore satisfy
\[
 B_2<B_{\rm tw}<B_*<B_\flat<\frac{31}{32}.
\]

For completeness, even the boundary $31/32$ implies a stronger
unitary region than Theorem~\ref{thm:main}. Indeed, for a principal
or quadratic character $\xi$, every nontrivial zero $\beta+iu$ then
satisfies
\[
 1-\beta\geq\frac1{32},\qquad
 (1-\beta)\HH(\xi,u)\geq\frac5{32},
\]
since $\HH\geq5$. Imaginary norm twists preserve the height.
Combining this consequence with Proposition~\ref{prop:nonreal}
gives, for every primitive unitary Hecke character,
\[
 L(s,\chi)\ne0\quad\text{if}\quad
 \sigma>1-\frac1{112\,\HH(\chi,t)},
\]
with the usual principal poles permitted. The boundaries $B_\flat$,
$B_*$, $B_{\rm tw}$ and $B_2$ imply the same consequence.

Theorems~\ref{thm:zeta-main} and~\ref{thm:main} follow here from
the arithmetic estimates of Sections~\ref{sec:direct}--\ref{sec:real-zeros}
and classical positivity. Their nonvanishing conclusions also follow
from the preceding half-plane results together with classical positivity.

\appendix
\section{Numerical inequalities}\label{app:constant-audit}
In this appendix, we collect the numerical inequalities used in
Sections~\ref{subsec:main-real}, \ref{subsec:small-integers-sieve},
\ref{subsec:cutoff-optimization}, and~\ref{subsec:quadratic-hecke}.
All inequalities hold in every degree, including the smallest permitted
parameter values.

\medskip\noindent\emph{The degree and discriminant.}
Minkowski's bound implies
\[
 D_K\geq\left(\frac\pi4\right)^n
                  \left(\frac{n^n}{n!}\right)^2.
\]
For $a_n=(\pi/4)^n(n^n/n!)^2e^{-n/2}$ we have $a_3>1$ and
\[
 \frac{a_{n+1}}{a_n}
 =\frac\pi{4\sqrt e}\left(1+\frac1n\right)^{2n}
 \geq\frac\pi{\sqrt e}>1.
\]
Thus $\log D_K\geq n/2$ for $n\geq3$. For $n=2$, the integer
$D_K\geq3$ gives the same inequality. Also $\log D_K>1$ for
$K\ne\Q$. Consequently
\[
 \frac{\BK}{\log D_K}\leq14+2\log(2n)
 \leq16\log(2n),
\]
which proves \eqref{eq:degree-shape}.

\medskip\noindent\emph{The polynomial degree and prime cutoff.}
For $D\geq1$,
$\log(D+1)\leq\sqrt D$: the difference is positive at $D=1$ and its
derivative is
$(\sqrt D-1)^2/(2\sqrt D(D+1))\geq0$.
With $d\geq2$, $s=d-1$, $H_0=16d^2$, and $D=16d^2X$, the condition
$X\geq d^2$ gives $D\geq16d^4\geq2H_0$ and
\[
 \left(1+\frac{d-2}{16d^2}\right)\frac{d-1}{d}
 \leq1-\frac{15}{16d},\qquad
 \frac{2d\vartheta(X)}D\leq\frac1{2d},\qquad
 \frac{d(d-1)}D\log(D+1)\leq\frac14.
\]
The last inequality follows from $\sqrt D\geq4d^2$.
The remaining height and small-prime contributions are bounded by
\[
 5+23\log2+14\log d\leq24+14\log d\leq32\log(2d).
\]
The last step follows from $d\geq2$ and $\log2>1/2$.

\medskip\noindent\emph{The error bound and integer cutoff.}
Put $H=\HD_K(1,0)$, with $E,d,B_E$ as in~\eqref{eq:auxiliary-E}.
The bound $\log(2+B_E)\leq\log(2d)+B_E/d$ and $e^2<8$ give
$\mathcal E_E(2)\leq80H$ in Lemma~\ref{lem:cutoff-budget}.
For $k=\lceil176H/\log2\rceil$ and $X=2^k$,
\[
 176\leq t=(\log X)/H<177,\qquad X>d^2,\qquad \log X>2.
\]
The exact polynomial inequality in Proposition~\ref{thm:inflated-zeta} is
\[
 P(t)=-113t^2+39820t-3507200,\qquad
 P(176)=832,\quad P(177)=763,\quad P''(t)=-226.
\]
Concavity gives $P(t)\geq763>0$ throughout $[176,177]$, proving
$(1-\beta)H\geq1/1370$. No small-degree or small-discriminant
exception is needed. The cutoff choice is discussed in
Remark~\ref{rem:cutoff-scope}.

For a quadratic class field $F/K$,
\[
 \HD_F(1,0)\leq2\HD_K(\xi,0)+2n\log2-1
 \leq3\HD_K(\xi,0).
\]
Since $3\cdot1370=4110$, the quadratic real-zero denominator is $4110$.
The nonreal and real-off-axis bounds have denominators $112$ and $1000$
at the smaller height $\HH$. Consequently $4110$ is also a valid
uniform denominator. The range and conductor reformulations use
$2\cdot4110=8220$ and $6\cdot4110=24660$, respectively.

\Needspace{4\baselineskip}
\printauthorcontact

\begin{thebibliography}{OpeLean}
\small
\raggedright

\bibitem[Ban26a]{BanksBase} W. D. Banks, \emph{Landau--Siegel zeros over a
base field and effective Brauer--Siegel},
\href{https://arxiv.org/abs/2610.31402v2}{arXiv:2610.31402v2},
version 2 posted 26 October 2026; first version 22 October 2026.

\bibitem[Ban26b]{BanksRat} W. D. Banks, \emph{On the OpenAI proof that
Landau--Siegel zeros do not exist},
\href{https://arxiv.org/abs/2610.15483v1}{arXiv:2610.15483v1},
11 October 2026.

\bibitem[Bar26]{Barreto} K. Barreto, \emph{An elementary proof of the
non-existence of Landau--Siegel zeros}, manuscript, 19 October 2026.

\bibitem[Bra47]{Brauer} R. Brauer, \emph{On the zeta-functions of algebraic
number fields}, Amer. J. Math. \textbf{69} (1947), 243--250.

\bibitem[Cha26]{Chakhkiev26}
K.~Chakhkiev, \emph{A conditional improvement of the seven-eighths
zero-free threshold}, preprint, version 1, 7 October 2026, Zenodo.
\href{https://doi.org/10.5281/zenodo.23221313}{doi:10.5281/zenodo.23221313}.

\bibitem[Cou20]{Couveignes} J.-M. Couveignes, \emph{Enumerating number fields},
Ann. of Math. (2) \textbf{192} (2020), 487--497,
\href{https://doi.org/10.4007/annals.2020.192.2.4}{doi:10.4007/annals.2020.192.2.4}.

\bibitem[CT26]{CuretonThorner} D. Cureton and J. Thorner,
\emph{Report: A quasi-Riemann hypothesis for Dedekind zeta functions},
\href{https://hexagonmath.org/pdf/2610.00200v2}{hexagon:2610.00200v2},
October 2026.

\bibitem[FK26]{FreiKai} C. Frei and W. Kai,
\emph{Exceptional zeros of Hecke $L$-functions},
\href{https://hexagonmath.org/pdf/2610.00466v2}{hexagon:2610.00466v2},
version 2 posted 29 October 2026; first version 22 October 2026.

\bibitem[Gre26]{Green} B. Green, \emph{On Landau--Siegel zeros},
\href{https://hexagonmath.org/pdf/2610.00311v2}{hexagon:2610.00311v2},
October 2026.

\bibitem[Ker26]{Kerr} B. Kerr, \emph{A simpler proof that there are no
Landau--Siegel zeros}, \href{https://arxiv.org/abs/2610.21099v1}{arXiv:2610.21099v1},
15 October 2026.

\bibitem[Kom26]{Kominers} S. D. Kominers, \emph{Small algebraic integers and
Frobenius prime sums},
\href{https://hexagonmath.org/pdf/2610.00451v1}{hexagon:2610.00451v1},
October 2026.

\bibitem[Liu26a]{LiuImproved} B. Liu, \emph{Improved zero-free half-planes
for the quasi-Riemann hypothesis},
\href{https://arxiv.org/abs/2610.12234v2}{arXiv:2610.12234v2},
12 October 2026.
The first version, \emph{Slightly improved zero-free half-planes for
the quasi-Riemann hypothesis}, was posted on 8 October 2026:
\href{https://arxiv.org/abs/2610.12234v1}{arXiv:2610.12234v1}.

\bibitem[Liu26b]{LiuHecke} B. Liu, \emph{Zero-free half-planes for Hecke
$L$-functions over number fields and Quasi-Riemann Hypothesis},
\href{https://arxiv.org/abs/2610.26835v2}{arXiv:2610.26835v2},
29 October 2026.

\bibitem[Liu26c]{Liu26c}
B. Liu, \emph{An improved zero-free half-plane for Hecke $L$-functions over number fields and Quasi-Riemann
Hypothesis},
\href{https://hexagonmath.org/2610.00655?version=3}{hexagon:2610.00655v3}, 3 November 2026.

\bibitem[Liu26d]{Liu26d}
B. Liu, \emph{Selected character moments, zero-free half-planes for Hecke $L$-functions over number fields, and Quasi-Riemann Hypothesis},
\href{https://hexagonmath.org/2611.00082v1}{hexagon:2611.00075v1}, 3 November 2026.

\bibitem[Mas81]{Masser} D. W. Masser, \emph{On polynomials and exponential
polynomials in several complex variables}, Invent. Math.
\textbf{63} (1981), 81--95,
\href{https://doi.org/10.1007/BF01389194}{doi:10.1007/BF01389194}.

\bibitem[Mer26]{Mermet26}
I.~J.~Mermet, \emph{The Quasi-Riemann Hypothesis: A Zero-Free
Half-Plane $\Re(s)>0.8749570698$}, manuscript dated 8 October 2026,
with accompanying Lean sources, GitHub repository
\href{https://github.com/CrossNox/quasi-riemann-hypothesis-extension}{CrossNox/quasi-riemann-hypothesis-extension},
accessed 28 October 2026.

\bibitem[Mil20]{MilneCFT} J. S. Milne, \emph{Class Field Theory},
version 4.03, 6 August 2020,
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{course notes}.

\bibitem[New26]{Newton26}
T.~Newton,
\emph{Prime Errors and the Quasi-Riemann Frontier:
A Certified Conditional Boundary and Its Parameter-Optimization Barrier},
preprint, 16 October 2026, Zenodo.
\href{https://doi.org/10.5281/zenodo.23414581}{doi:10.5281/zenodo.23414581}.

\bibitem[Ope26a]{QRH}
OpenAI, \emph{The Quasi-Riemann Hypothesis: A Zero-Free Half-Plane
$\Rea s>7/8$}, preprint, 30 September 2026.
\href{https://github.com/openai/math/blob/main/preprints/The-Quasi-Riemann-Hypothesis-September-30-2026/paper.pdf}{Public manuscript}.

\bibitem[Ope26b]{OpenAI} OpenAI, \emph{Uniform exclusion of
Landau--Siegel zeros}, preprint, 1 October 2026.
\href{https://github.com/openai/math/blob/main/preprints/Uniform-exclusion-of-Landau-Siegel-zeros-October-1-2026/paper.pdf}{Dated manuscript}.

\bibitem[Ope26c]{QRHshort}
OpenAI, \emph{The Quasi-Riemann Hypothesis}, shorter proof of the
$11/12$ region, 5 October 2026.
\href{https://github.com/openai/math/blob/main/preprints/The-Quasi-Riemann-Hypothesis-October-5-2026/paper2.pdf}{Dated manuscript}.

\bibitem[OpeLean]{LSLean} OpenAI, \emph{Uniform exclusion of
Landau--Siegel zeros}, accompanying Lean sources, 2026.
\href{https://github.com/openai/math/blob/main/lean/OAI/NumberTheory/SiegelZeros/Main.lean}{\texttt{OAI.NumberTheory.SiegelZeros.Main}};
\href{https://github.com/openai/math/blob/main/lean/docs/003.md}{formalization scope}.
Accessed 29 October 2026.

\bibitem[Osa87]{Osada} H. Osada, \emph{The Galois groups of the polynomials
$X^n+aX^l+b$}, J. Number Theory \textbf{25} (1987), 230--238.

\bibitem[Poo15]{Poonen} B. Poonen, \emph{Tate's thesis},
MIT 18.786 lecture notes, Spring 2015,
\href{https://math.mit.edu/\string~poonen/786/notes.pdf}{lecture notes}.

\bibitem[Raj98]{Rajan} C. S. Rajan, \emph{Distribution of values of Hecke
characters of infinite order}, Acta Arith. \textbf{85} (1998), 279--291,
\href{https://doi.org/10.4064/aa-85-3-279-291}{doi:10.4064/aa-85-3-279-291}.

\bibitem[Wei26]{Wei26}
L.~Wei, \emph{Quasi-Riemann boundary refinement in Lean},
GitHub repository, 2026,
\href{https://github.com/LW56e2/quasi-riemann-improved}{LW56e2/quasi-riemann-improved},
accessed 28 October 2026.

\bibitem[XS26]{XS26}
Y.~Xu and H.~Sang,
\emph{Amplified moments and a refinement of the quasi-Riemann hypothesis},
preprint, revised 15 October 2026,
\href{https://arxiv.org/abs/2610.15291v2}{arXiv:2610.15291v2}.
\end{thebibliography}
\end{document}